\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,longtable,flafter,placeins}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,fit,calc}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Frankl-complete configurations and Morris's asymptotic conjecture},pdfauthor={Mingchang Liu},pdfsubject={Frankl-complete configurations; manuscript V2},pdfkeywords={Union-closed families, Frankl-complete configurations, extremal set theory}}
\usepackage[margin=1.05in]{geometry}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\DeclareMathOperator{\FC}{FC}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\ex}{ex}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\one}{\mathbf{1}}

\newcommand{\up}{\mathord{\uparrow}}
\newcommand{\cl}[1]{\langle #1\rangle}
\newcommand{\G}{\mathcal G}
\newcommand{\K}{\mathcal K}
\newcommand{\B}{\mathcal B}

\newcommand{\HH}{\mathcal H}
\newcommand{\J}{\mathcal J}
\newcommand{\T}{\mathcal T}
\newcommand{\wt}{\widehat}
\numberwithin{equation}{section}
\title[Frankl-complete configurations]{Frankl-complete configurations and Morris's asymptotic conjecture}
\author{Mingchang Liu}
\email{mliu416@gatech.edu}
\date{}
\subjclass[2020]{05D05, 05C65}
\keywords{Union-closed family, Frankl-complete configuration, extremal set theory}

\begin{document}
\begin{abstract}
Let $\FC(k,n)$ be the least $m$ such that every family of $m$ distinct
$k$-subsets of $[n]$ is Frankl-complete: each finite union-closed extension
has an element of the original support in at least half its members.
We prove that $\FC(k,n)=\Theta_k(n^{k-2})$ for every fixed $k\ge2$,
settling Morris's asymptotic conjecture. The upper bound combines robust
weighted certificates for recursive pair constructions with the
intersection-semilattice method. For four-sets, an explicit certificate for
Morris's ordered-block construction gives $\FC(4,n)\ge n^2/4-O(n)$.
We also determine the sharp Frankl-completeness and robustness thresholds
for four-uniform sunflowers with a two-point core. Separately, exact
certificates and exhaustive enumeration establish $\FC(4,9)=16$; a further
certificate refutes a lexicographic extremality conjecture of Pulaj and Wood.
\end{abstract}
\maketitle

\section{Introduction and main results}
\label{sec:introduction}

A finite family of sets is \emph{union-closed} if it contains the union of
any two of its members. An element is \emph{abundant} in a finite family if
it belongs to at least half of its members, and \emph{scarce} if it belongs
to fewer than half. Frankl's union-closed sets conjecture asserts that
every such family, other than the empty family and $\{\varnothing\}$, has
an abundant element. A local approach asks which
prescribed configurations already force this conclusion on their own support.

A configuration $\mathcal G$ with support $U=\bigcup\mathcal G$ is
\emph{Frankl-complete}, or \emph{FC}, if every finite union-closed extension
$\mathcal F\supseteq\mathcal G$ has some $u\in U$ in at least
$|\mathcal F|/2$ members. The extension may contain additional points.
A configuration that is not FC is called \emph{Non-FC}; its witnessing
extension may still have abundant points outside $U$. The empty configuration
is Non-FC, since its support has no point satisfying the required conclusion.

For $1\le k\le n$, write $\FC(k,n)$ for the least
$m\in\{1,\ldots,\binom nk\}$ such that every $m$-member subfamily of
$\binom{[n]}k$ is FC, whenever such an $m$ exists. Unused ambient points
are permitted. Morris proved existence for $n\ge2k-2$
\cite[Theorem~11]{Morris2006} and stated, with a proof sketch, the lower bound
$\FC(k,n)\ge c_kn^{k-2}$ for fixed $k\ge2$ and some $c_k>0$
\cite[Theorem~12]{Morris2006}. He conjectured that this lower bound
has the correct order. Our main result proves the matching upper bound.
Appendix~\ref{app:lower} also gives a self-contained lower-bound proof.

\begin{theorem}\label{thm:main}
For every fixed integer $k\ge2$, there are constants $c_k,C_k>0$ and
$n_0(k)$ such that
\[
 c_kn^{k-2}\le\FC(k,n)\le C_kn^{k-2}
 \qquad(n\ge n_0(k)).
\]
\end{theorem}

Thus $\FC(k,n)=\Theta_k(n^{k-2})$, as proposed in
\cite[Section~7, Conjecture~2]{Morris2006}. The case $k=2$ is elementary.
For $k=3$, Pulaj proved the sharper identity
$\FC(3,n)=\lfloor n/2\rfloor+1$ for $n\ge4$
\cite[Corollary~12]{Pulaj2023}.

For a $k$-uniform hypergraph $H$, let $\ex(n,H)$ be the maximum number of
edges in an $n$-point $k$-uniform hypergraph containing no copy of $H$.
To prove the general upper bound, we construct for each $k$ a finite FC
configuration $\mathcal T_k$ with $\ex(n,\mathcal T_k)=O_k(n^{k-2})$.
The construction is recursive:
replace each old generator by many extensions, each adjoining a fresh pair.
The appended pairs are disjoint, even when the old generators overlap.
The key step is a robust lifting theorem. A nonnegative weighted
certificate alone does not supply an induction hypothesis for this operation;
we require a positive margin proportional to a boundary count. Three maps between pair fibres,
stability defects and boundaries show that this stronger certificate survives
the replacement.

Starting from a singleton gives the configurations of odd uniformity;
starting from a pair gives those of even uniformity. F\"uredi's
intersection-semilattice theorem\,\cite{Furedi1983} forces these configurations
at order $n^{k-2}$. The embedding follows a chain of sunflower cores whose
sizes differ by two, keeping new vertices distinct across branches.
For $k\ge4$, the same extremal bound also follows from F\"uredi and Jiang's
theorem on reducible hypergraph trees\,\cite[Theorem~6.6]{FurediJiang2015}.
Section~\ref{sec:general-extremal} gives a direct semilattice proof and
explains the alternative application. The new ingredient is the robust FC
construction within this extremal class. Its nested form is essential:
ordinary sunflowers are Non-FC in uniformity at least five, by
Proposition~\ref{con-sunflower-obstruction}.

The four-uniform refinements have two purposes: to determine the sharp
local certificate thresholds and to give explicit quadratic bounds.
The first exhibits the distinction between an FC certificate and the
stronger boundary certificate. Let $C=\{x,y\}$
and let $P_1,\ldots,P_t$ be disjoint pairs outside $C$, and put
\begin{equation}\label{eq:sunflower-definition}
 \mathcal S_t=\{C\cup P_i:1\le i\le t\}.
\end{equation}

\begin{theorem}\label{thm:sunflower}
For $t\ge1$, $\mathcal S_t$ is FC if and only if $t\ge9$.
At $t=9$, weight $3$ on each core point and weight $1$ on each petal point
certify that $\mathcal S_9$ is FC.
\end{theorem}

This sharp certificate can have zero share on a family with positive
generator boundary. It therefore cannot be used directly as a robust seed.
Proposition~\ref{prop:robust-sunflower} shows that $\mathcal S_t$ is robustly
FC, in the sense of Section~\ref{sec:certificate-principles}, exactly when
$t\ge10$. The main induction uses the generic singleton and pair seeds;
it does not require this refinement.

For four-sets, the sharp local criterion gives quantitative estimates beyond
the unspecified constant in Theorem~\ref{thm:main}.

\begin{theorem}\label{thm:quadratic}
For $n\ge11$ and $q=\lfloor(n-7)/4\rfloor$,
\begin{equation}\label{eq:main-bounds}
 \FC(4,n)\ge 1+q(2n-4q-3).
\end{equation}
For $n\ge20$,
\[
 \FC(4,n)\le 1+\left\lfloor\frac{160}{3}n(n-1)\right\rfloor.
\]
Moreover, as $n\to\infty$,
\begin{equation}\label{eq:sharp-four-summary}
 (1/4+o(1))n^2\le\FC(4,n)\le(18+o(1))n^2.
\end{equation}
\end{theorem}

The two explicit bounds are proved in
Appendices~\ref{app:elementary} and~\ref{app:lower}.
The negative certificate improves the coefficient $6/25$ in the lower bound
stated with a proof sketch by Morris \cite[Theorem~12(b)]{Morris2006} to $1/4$,
using his ordered-block construction. Union closure also gives the higher-uniformity
bound $\FC(k,n)\ge n^{k-2}/(2(k-2)!)-O_k(n^{k-3})$ for fixed $k\ge4$
(Corollary~\ref{cor:morris-all-k}). The upper coefficient $18$ follows from
Chung and Frankl's triple-star theorem, as explained in
Corollary~\ref{cor:asymptotic-refinement}.

The analytic argument determines the order of growth for fixed uniformity.
A separate, computer-assisted argument determines the exact threshold on
nine points from negative witnesses and exhaustive certificate coverage.

\begin{theorem}[Computer-assisted]\label{thm:finite-main}
Every configuration of sixteen distinct four-subsets of a nine-point set
is FC, and there is a Non-FC configuration of fifteen such sets. Thus
$\FC(4,9)=16$.
\end{theorem}

Previously known thresholds include $\FC(4,5)=5$ (Morris\,\cite{Morris2006}),
$\FC(4,6)=7$ (Mari\'c, Vu\v{c}kovi\'c and \v{Z}ivkovi\'c\,\cite{MaricVuckovicZivkovic2019}),
and $\FC(4,7)=10$, $\FC(4,8)=12$ (Pulaj and Wood
\cite[Theorems~2.2--2.3]{PulajWood2025}). Pulaj and Wood obtained
$14\le\FC(4,9)\le21$ \cite[Theorem~2.6 and Corollary~2.7.2]{PulajWood2025}.
We also refute their Conjecture~1: the first fourteen four-subsets in their
lexicographic order are FC, while a spanning fourteen-block configuration
on the same nine points is Non-FC. This counterexample has a compact
proof using the published value $\FC(4,8)=12$ and the explicit negative witness.

The first version of this work treated the four-uniform case and the finite
classification \cite{LiuV1}. Sections~\ref{sec:certificate-principles}--\ref{sec:general-extremal}
develop the robust certificate, prove its lifting theorem, and combine it
with extremal forcing to prove Theorem~\ref{thm:main}.
Section~\ref{sec:sunflower} gives the sharp four-uniform refinements, and
Section~\ref{sec:finite} gives the exact finite classification.

\section{Weighted certificates and robustness}
\label{sec:certificate-principles}

All sets and families in this paper are finite. For a ground set $U$, write
$2^U$ for its power set and $\binom{U}{k}$ for its $k$-subsets. A
\emph{restriction} of a configuration to $V\subseteq U$ means
$\mathcal{G}[V]=\{G\in\mathcal{G}:G\subseteq V\}$, not the family of all
intersections $G\cap V$. Distinct generators of the same size cannot generate
further sets of that size by taking unions.

\begin{definition}
For $\mathcal{G}\subseteq2^U$, a family $\mathcal{B}\subseteq2^U$ is
\emph{admissible} if it is union-closed and stable under adjoining every
generator:
\begin{equation}\label{eq:admissibility}
 B\in\mathcal{B},\ G\in\mathcal{G}
 \quad\Longrightarrow\quad B\cup G\in\mathcal{B}.
\end{equation}
Neither $\varnothing$ nor the generators are required to belong to
$\mathcal{B}$.
\end{definition}

Let $\mathcal{A}=\cl{\mathcal{G}\cup\{\varnothing\}}$ denote the union closure
of the generators together with the empty set. Stability under $\mathcal{G}$
implies stability under every member of $\mathcal{A}$. For $u\in U$, put
\[
 \mathcal{B}_u=\{B\in\mathcal{B}:u\in B\},
 \qquad \rho_u(\mathcal{B})=2|\mathcal{B}_u|-|\mathcal{B}|.
\]
Given nonnegative weights $w=(w_u)_{u\in U}$ with total $W>0$, define the
\emph{weighted share}
\begin{equation}\label{eq:share}
 Q_w(\mathcal{B})=
 \sum_{B\in\mathcal{B}}\left(\sum_{u\in B}w_u-\frac W2\right)
 =\frac12\sum_{u\in U}w_u\rho_u(\mathcal{B}).
\end{equation}

The following sufficient form of Poonen's criterion\,\cite{Poonen1992} uses the standard
decomposition into exact outside traces; see
Mari\'c, Vu\v{c}kovi\'c and \v{Z}ivkovi\'c\,\cite[Appendix~A.1]{MaricVuckovicZivkovic2019}.

\begin{lemma}[Weighted transfer]\label{lem:weighted-transfer}
Suppose $U=\supp(\mathcal{G})$ and $Q_w(\mathcal{B})\geq0$ for every
admissible $\mathcal{B}\subseteq2^U$. Then $\mathcal{G}$ is FC.
\end{lemma}
\begin{proof}
Let $\mathcal{F}\supseteq\mathcal{G}$ be a union-closed extension on
$U\sqcup Z$. For each $T\subseteq Z$, the exact outside-trace family
\[
 \mathcal{B}_T=\{S\subseteq U:S\cup T\in\mathcal{F}\}
\]
is admissible. Indeed, unions of sets with outside trace $T$ still have trace
$T$, and adjoining a generator does not change that trace. Summing the
nonnegative shares over all $T$ gives
\[
 \sum_{u\in U}w_u|\mathcal{F}_u|\geq\frac W2|\mathcal{F}|.
\]
If every original coordinate occurred fewer than $|\mathcal{F}|/2$ times, this
would contradict $W>0$.
\end{proof}

Morris defines FC families using the union closure of the generators together
with the empty set. The two conventions are equivalent. Any union-closed
extension of $\mathcal A$ contains $\mathcal G$, so FC for $\mathcal G$
implies FC for $\mathcal A$. Conversely, adjoining $\varnothing$ to any
union-closed extension of $\mathcal G$ gives an extension of $\mathcal A$;
occurrence counts are unchanged, so abundance in the enlarged family implies
abundance in the original one. An FC configuration remains FC when further
generators are adjoined. Hence every restriction or subconfiguration of a
Non-FC configuration is Non-FC.

\begin{lemma}[Inheritance through union closure]\label{lem:nonfc-closure}
If $\mathcal G$ is Non-FC and
$\mathcal H\subseteq\cl{\mathcal G\cup\{\varnothing\}}$, then
$\mathcal H$ is Non-FC.
\end{lemma}
\begin{proof}
Choose a union-closed extension of $\mathcal G$ in which every point of
$\supp(\mathcal G)$ is scarce. Adjoin $\varnothing$ if necessary; this
preserves strict scarcity. The extension contains
$\cl{\mathcal G\cup\{\varnothing\}}$ and hence $\mathcal H$.
Since $\supp(\mathcal H)\subseteq\supp(\mathcal G)$, the same extension
witnesses that $\mathcal H$ is Non-FC. This also covers the empty
configuration under the convention of Section~\ref{sec:introduction}.
\end{proof}

The following integer negative-certificate criterion is
\cite[Theorem~2]{MaricVuckovicZivkovic2019}. We recall a variant of the
constructive tag proof from its Appendix~A.2, using singleton tag traces
and full cubes on all larger traces.

\begin{lemma}[Negative certificates]\label{lem:negative-certificate}
Let $U=\supp(\mathcal{G})$. Suppose $\mathcal{B}_1,\ldots,\mathcal{B}_s$
are admissible and $\lambda_1,\ldots,\lambda_s$ are nonnegative integers such
that
\begin{equation}\label{eq:strict-negative}
 \sum_{j=1}^s\lambda_j\rho_u(\mathcal{B}_j)<0
 \qquad (u\in U).
\end{equation}
Then $\mathcal{G}$ is Non-FC.
\end{lemma}
\begin{proof}
Set $M=|\mathcal{A}|+1$. Introduce $M\lambda_j$ distinct new tag points for
each $j$, and let $Z$ be the set of all tags. Define an extension
$\mathcal{F}\subseteq2^{U\sqcup Z}$ by prescribing its exact tag-trace
families: the trace $\varnothing$ has family $\mathcal{A}$; a singleton tag
of type $j$ has family $\mathcal{B}_j$; and every tag trace of size at least
two has family $2^U$.

This extension contains $\mathcal{G}$ and is union-closed. Equal singleton
traces use closure of the corresponding $\mathcal{B}_j$; a singleton trace
and an empty trace use stability under $\mathcal{A}$; and different singleton
traces, or any trace of size at least two, enter a full-cube family. Such a
full cube has zero imbalance in every original coordinate. Consequently
\[
 \rho_u(\mathcal{F})
 =\rho_u(\mathcal{A})+M\sum_j\lambda_j\rho_u(\mathcal{B}_j)
 \leq |\mathcal{A}|-M<0.
\]
The inequality uses the integrality and strict negativity of the sum in
\eqref{eq:strict-negative}. Every coordinate in $U$ is therefore scarce.
\end{proof}

Rational nonnegative multipliers also suffice: clear their denominators
before applying the lemma. The certificate describes a genuine finite extension
without listing all its members. In particular, a negative vector alone is insufficient: the rows must
come from actual admissible families. We use the \emph{coatom families}
\begin{equation}\label{eq:coatom-template}
 \mathcal{E}_z=2^{U\setminus\{z\}}
 \cup\up\{G\in\mathcal{G}:z\in G\}
\end{equation}
in many of the constructions below. The upward closure is taken within $U$. Both parts
are union-closed in the required way; a generator avoiding $z$ preserves the
lower cube, and a generator containing $z$ enters the upward part.

For the following definitions, write $V$ for a finite ground set and
$w=(w_v)_{v\in V}$ for nonnegative weights of total $W>0$.
For a nonempty $C\subseteq V$ define
\begin{align}
 x_C^V(\K)&=\bigl|\{A\subseteq V\setminus C:A\notin\K,\ A\cup C\in\K\}\bigr|,\label{eq:x}\\
 y_C^V(\K)&=\bigl|\{A\in\K:A\cup C\notin\K\}\bigr|.\label{eq:y}
\end{align}
The first count compares opposite corners, with $C$ empty and full. In contrast, the second counts \emph{all} failures of stability, including sources meeting $C$ in a proper nonempty subset. Both counts will be needed when the family is sliced by the new coordinates.
For example, on $V=[4]$, the family $\K=\{\{1\},\{1,2,3,4\}\}$ is union-closed and stable under
adjoining $\{1,2,3,4\}$, but adjoining $C=\{1,2\}$ fails at the source
$\{1\}$. A defect count restricted to sources disjoint from $C$ would miss
this failure.

\begin{definition}
A nonempty configuration $\G$ of nonempty sets, on its support
$V=\supp(\G)$, is \emph{robustly FC} if there are weights as above and
$\delta>0$ such that, for every $\G$-admissible $\K\subseteq2^V$,
\begin{equation}\label{eq:robust}
 Q_w(\K)\ge\delta\sum_{C\in\G}x_C^V(\K).
\end{equation}
\end{definition}
Every robustly FC configuration is FC by Lemma~\ref{lem:weighted-transfer}.

Robustness requires the certificate to retain a positive share whenever a
nonzero generator boundary is present. More precisely, fix weights $w$ with
$Q_w(\K)\ge0$ for every admissible $\K$, and put
$X(\K)=\sum_{C\in\G}x_C^V(\K)$. A positive margin in~\eqref{eq:robust}
exists exactly when $X(\K)>0$ implies $Q_w(\K)>0$. Indeed, there are only
finitely many admissible families, so the minimum of $Q_w(\K)/X(\K)$ over
those with positive boundary is positive. This collection is nonempty:
$\K=\{V\}$ has $X(\K)=|\G|$. Families with zero boundary already have
nonnegative share. The margin provides room to absorb the stability defects
that arise when a lifted family is sliced by its new coordinates. At nine
petals, a zero-share family with positive boundary prevents this, whereas
ten petals admit a positive margin; see Proposition~\ref{prop:robust-sunflower}.

\begin{lemma}[Finite-defect bound]\label{lem:defect}
Suppose~\eqref{eq:robust} holds, and let $v=|V|$, $m=|\G|$. Set
\begin{equation}\label{eq:L}
 L=2^v\bigl(m\delta+W/2\bigr).
\end{equation}
Then every union-closed $\K\subseteq2^V$, whether admissible or not, satisfies
\begin{equation}\label{eq:defect}
 Q_w(\K)\ge\delta\sum_{C\in\G}x_C^V(\K)
       -L\sum_{C\in\G}y_C^V(\K).
\end{equation}
\end{lemma}
\begin{proof}
Write $X=\sum_Cx_C^V(\K)$ and $Y=\sum_Cy_C^V(\K)$. If $Y=0$, the family is admissible and~\eqref{eq:defect} is~\eqref{eq:robust}. If $Y\ge1$, then $X\le m2^v$ and $Q_w(\K)\ge-W2^{v-1}$. Thus $\delta X-Q_w(\K)\le L\le LY$.
\end{proof}

\begin{lemma}[Seeds]\label{lem:seeds}
A single singleton is robustly FC with weight $1$ and $\delta=1/2$. A single pair is robustly FC with both weights $1$ and $\delta=1$.
\end{lemma}
\begin{proof}
On the singleton universe $V=\{u\}$, admissibility implies
\[
 Q_w(\K)=\tfrac12\bigl(\one_{V\in\K}-\one_{\varnothing\in\K}\bigr)
        =\tfrac12 x_V^V(\K).
\]
On the pair universe $V=\{u,v\}$, singleton members have share zero, while the empty and full members have shares $-1$ and $1$. Therefore
\[
 Q_w(\K)=\one_{V\in\K}-\one_{\varnothing\in\K}=x_V^V(\K).
\]
In both cases admissibility rules out an empty member without a full member.
\end{proof}

\section{Robust pair lifting}
\label{sec:robust-lifting}
Let $\G$ be a nonempty configuration of nonempty sets on its support $V$.
For each $C\in\G$ choose a positive integer $t_C$ and introduce new pairs
$P_{C,1},\ldots,P_{C,t_C}$. All these pairs, including pairs belonging to different generators, are mutually disjoint and disjoint from $V$. Set
\[
 R=\bigcup_{C,j}P_{C,j},\qquad U=V\sqcup R,\qquad
 \wt\G=\{C\cup P_{C,j}:C\in\G,\ 1\le j\le t_C\}.
\]
The new pairs distinguish the generators of $\wt\G$; no original generator is retained.

\begin{theorem}[Robust pair-petal lifting]\label{thm:lifting}
Suppose $\G$ is robustly FC with certificate $(w,\delta)$, and let $L$ be as in~\eqref{eq:L}. Put
\[
 a=\max_{C\in\G}(2^{|C|}-1),\qquad \tau=\max_{C\in\G}t_C.
\]
Suppose an integer $\lambda$ and the branch counts satisfy
\begin{equation}\label{eq:constants}
 \lambda\delta\ge2a,\qquad
 t_C\ge2a,\qquad t_C\ge6a\lambda L\quad(C\in\G).
\end{equation}
Then $\wt\G$ is robustly FC. A certificate is obtained by giving each old point $v$ weight $\lambda w_v$, each new point weight $1$, and taking
\[
 \wt\delta=a/\tau.
\]
\end{theorem}

\begin{proof}
Let $\B\subseteq2^U$ be any $\wt\G$-admissible family. For each old generator $C$ put
\[
 X_C=x_C^U(\B),\qquad Y_C=y_C^U(\B).
\]
For a new pair $P$, a fibre is indexed by $A\subseteq U\setminus P$ and consists of the members of $\B$ among $A$, $A\cup\{p\}$, $A\cup\{q\}$, $A\cup P$, where $P=\{p,q\}$. Call it positive if its empty endpoint is absent and its full endpoint is present, and negative if its empty endpoint is present and its full endpoint is absent. Let $N_C^+$ and $N_C^-$ be the totals over the $t_C$ pair directions belonging to $C$.

The local shares $|B\cap P|-1$ are $-1,0,0,1$ at these four positions. Consequently,
\begin{equation}\label{eq:pairidentity}
 \sum_{j=1}^{t_C}\sum_{B\in\B}(|B\cap P_{C,j}|-1)=N_C^+-N_C^-.
\end{equation}
We bound the negative fibres, positive fibres and new boundaries as follows:
\begin{align}
 N_C^-&\le aX_C,\label{eq:negative}\\
 t_CY_C&\le3aN_C^+,\label{eq:positive}\\
 \sum_{j=1}^{t_C} x_{C\cup P_{C,j}}^U(\B)&\le t_CX_C+N_C^+.\label{eq:newboundary}
\end{align}

\paragraph{Negative fibres: proof of~\eqref{eq:negative}.}
A negative fibre has $A\in\B$ and $A\cup P\notin\B$, with $A\cap P=\varnothing$. Put $c=A\cap C$. The set $c$ must be a proper subset of $C$, since $\wt\G$-admissibility would otherwise give
$A\cup P=A\cup(C\cup P)\in\B$. Define
\[
 Z=(A\setminus C)\cup P.
\]
Stability gives $Z\cup C=A\cup C\cup P\in\B$. But $Z\notin\B$, since otherwise union with $A$ would supply the forbidden $A\cup P$. Thus $Z$ is counted by $X_C$.

Fix a proper $c\subsetneq C$. The map just given is injective among negative fibres with core trace $c$. For a fixed direction $P$, the source is determined by $Z$ and $c$ as $A=(Z\setminus P)\cup c$. If two different directions $P,P'$ had the same image $Z$, their source sets would have union $Z\cup c$, because $P$ and $P'$ are disjoint and both lie in $Z$. This is the absent full endpoint of either fibre, contradicting union closure. There are $2^{|C|}-1\le a$ possible proper traces $c$, proving the bound.

\paragraph{Positive fibres: proof of~\eqref{eq:positive}.}
Take a defect $A\in\B$, $A\cup C\notin\B$ counted by $Y_C$. No whole pair $P_{C,j}$ can lie in $A$: otherwise stability under $C\cup P_{C,j}$ would fill the defect. For every direction $P=P_{C,j}$ consider the fibre with empty endpoint
\[
 Z=(A\cup C)\setminus P.
\]
Its full endpoint belongs to $\B$ by stability. Its empty endpoint does not: union of $Z$ with $A$ would otherwise give $A\cup C$. Thus each defect gives $t_C$ positive fibres.

For a fixed positive fibre and direction $P$, the source $A$ is fixed outside $C\cup P$. Its trace on $C$ has at most $a$ possibilities, all proper; its trace on $P$ has at most three possibilities, all proper. Hence that fibre has at most $3a$ preimages, proving~\eqref{eq:positive}.

\paragraph{New boundaries: proof of~\eqref{eq:newboundary}.}
A boundary for $E=C\cup P$ has $A\subseteq U\setminus E$, $A\notin\B$, and $A\cup C\cup P\in\B$. If $A\cup C\in\B$, then $A$ is counted by $X_C$, and each such $A$ can arise for at most $t_C$ directions. Otherwise $A\cup C$ is the empty endpoint of a positive $P$-fibre. In this second case the fibre and direction determine $A$ uniquely by deleting $C$. This proves~\eqref{eq:newboundary}.

\paragraph{Summing the shares.}
For each exact new-point trace $S\subseteq R$, form
\[
 \K_S=\{D\subseteq V:D\cup S\in\B\}.
\]
It is union-closed. Moreover
\[
 \sum_Sx_C^V(\K_S)=X_C,\qquad
 \sum_Sy_C^V(\K_S)=Y_C.
\]
Thus Lemma~\ref{lem:defect} gives
\[
 \sum_SQ_w(\K_S)\ge\delta\sum_CX_C-L\sum_CY_C.
\]
The old and new coordinates partition the total weighted share, so~\eqref{eq:pairidentity} yields
\begin{align*}
 Q_{\wt w}(\B)
 &=\lambda\sum_SQ_w(\K_S)+\sum_C(N_C^+-N_C^-)\\
 &\ge\sum_C\bigl((\lambda\delta-a)X_C+N_C^+-\lambda LY_C\bigr)\\
 &\ge\sum_C\bigl(aX_C+\tfrac12N_C^+\bigr).
\end{align*}
The last step uses $\lambda\delta\ge2a$ and
\[
 \lambda LY_C\le\frac{3a\lambda L}{t_C}N_C^+\le\tfrac12N_C^+.
\]
Since $2a\le t_C\le\tau$, we have $a/\tau\le1/2$. Hence~\eqref{eq:newboundary} gives
\[
 Q_{\wt w}(\B)
 \ge\frac a\tau\sum_C(t_CX_C+N_C^+)
 \ge\frac a\tau\sum_{E\in\wt\G}x_E^U(\B).
\]
Thus weights $\lambda w$ on $V$ and $1$ on $R$ give a robust certificate
with margin $a/\tau$.
\end{proof}

\subsection{Recursive configurations}
Define $\T_1=\{\{u\}\}$ and $\T_2=\{\{u,v\}\}$. For $k\ge3$, obtain $\T_k$ by applying Theorem~\ref{thm:lifting} to $\T_{k-2}$, using the same allowed branch number $t_k$ at every generator.

\begin{corollary}\label{cor:patterns}
For every $k\ge1$, $\T_k$ is a finite robustly FC $k$-uniform configuration.
\end{corollary}
\begin{proof}
Lemma~\ref{lem:seeds} gives both initial cases, and the lifting theorem gives every subsequent step. Every numerical choice is finite and depends only on the preceding finite configuration, not on the eventual ambient size $n$.
\end{proof}

For completeness, one explicit recursion gives $v_r=|V(\T_r)|$, $m_r=|\T_r|$, $W_r=\sum_vw_v$, and the robustness constant $\delta_r$. Start with
\[
 (v_1,m_1,W_1,\delta_1)=(1,1,1,1/2),\qquad
 (v_2,m_2,W_2,\delta_2)=(2,1,2,1).
\]
At the $r$ to $r+2$ step, choose
\begin{align*}
 a_r&=2^r-1,&
 L_r&=2^{v_r}(m_r\delta_r+W_r/2),\\
 \lambda_r&=\left\lceil2a_r/\delta_r\right\rceil,&
 t_{r+2}&=\left\lceil\max\{2a_r,6a_r\lambda_rL_r\}\right\rceil.
\end{align*}
Then
\begin{align*}
 v_{r+2}&=v_r+2m_rt_{r+2},&m_{r+2}&=m_rt_{r+2},\\
 W_{r+2}&=\lambda_rW_r+2m_rt_{r+2},&\delta_{r+2}&=a_r/t_{r+2}.
\end{align*}
All weights can therefore be integers. For example, $v_3=97$ and $v_4=1730$.
Here $\T_4$ is a copy of $\mathcal S_{864}$; the sharper argument in
Proposition~\ref{prop:robust-sunflower} gives robustness already for
$\mathcal S_{10}$.
The factor $2^{v_r}$ in $L_r$ leads to iterated exponential growth; the
recursion is used to establish existence for fixed $k$.

Let
\[
 p=\begin{cases}1,&k\text{ odd},\\2,&k\text{ even},\end{cases}
 \qquad h=(k-p)/2.
\]
The configuration $\T_k$ has a rooted-tree description. Begin with a fixed $p$-point root. Every child appends a fresh pair, with all appended pairs globally disjoint. At successive levels the branch numbers are $t_{p+2},t_{p+4},\ldots,t_k$. The generators are the root-to-leaf unions, each having size $p+2h=k$.

For $k\ge5$ this is a nested configuration: its nontrivial levels have intersecting cores, and it is not an ordinary sunflower. Proposition~\ref{con-sunflower-obstruction} shows that ordinary $k$-uniform
sunflowers are Non-FC for every $k\ge5$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,
  every node/.style={font=\small},
  box/.style={draw,rounded corners=3pt,fill=white,inner sep=5pt},
  edge/.style={draw=black!65,line width=0.45pt}]
  \node[box,minimum width=2.6cm] (root) at (0,0)
    {$C_0=\{c_1,\ldots,c_p\}$};
  \node[box] (left) at (-3.6,-1.35) {$P_1$};
  \node[box] (mid) at (0,-1.35) {$P_i$};
  \node[box] (right) at (3.6,-1.35) {$P_t$};
  \draw[edge] (root.south) -- (left.north);
  \draw[edge] (root.south) -- (mid.north);
  \draw[edge] (root.south) -- (right.north);
  \node at (-1.8,-1.35) {$\cdots$};
  \node at (1.8,-1.35) {$\cdots$};
  \node[box] (a) at (-2,-2.85) {$P_{i1}$};
  \node[box] (b) at (0,-2.85) {$P_{ij}$};
  \node[box] (c) at (2,-2.85) {$P_{is}$};
  \draw[edge] (mid.south) -- (a.north);
  \draw[edge] (mid.south) -- (b.north);
  \draw[edge] (mid.south) -- (c.north);
  \node at (-1,-2.85) {$\cdots$};
  \node at (1,-2.85) {$\cdots$};
  \draw[edge] (left.south) -- (-3.6,-2.1);
  \draw[edge] (right.south) -- (3.6,-2.1);
  \node at (-3.6,-2.4) {$\vdots$};
  \node at (3.6,-2.4) {$\vdots$};
  \node[anchor=north,align=center] at (0,-3.45)
    {After two steps: $C_0\cup P_i\cup P_{ij}$, of size $p+4$.};
\end{tikzpicture}
\caption{Two successive levels of the rooted construction.
Boxes label the $p$-point root $C_0$, where $p\in\{1,2\}$, or a newly
added pair. Distinct pair labels
denote disjoint sets, all disjoint from $C_0$; paths with a common ancestor
share its pairs. Here $t=t_{p+2}$ and $s=t_{p+4}$, with omitted branches
indicated by ellipses. The full configuration $\T_k$ has $h=(k-p)/2$
extension levels; each generator is the union of the root and all pair
labels along a complete root-to-leaf path. Branch counts must satisfy
Theorem~\ref{thm:lifting}.}
\label{fig:pair-lifting}
\end{figure}

\section{Extremal forcing and the full conjecture}
\label{sec:general-extremal}
We use the following standard input, due to F\"uredi~\cite{Furedi1983}; the stated internal-kernel form is recorded in~\cite[Lemma 9]{ONeillVerstraete2021}.

\begin{theorem}[F\"uredi's intersection-semilattice theorem]\label{thm:furedi}
For fixed positive integers $k,s$, there is $\gamma(k,s)>0$ such that every nonempty $k$-uniform hypergraph $\HH$ on $[n]$ contains a $k$-partite subhypergraph $\HH^*$ with $|\HH^*|\ge\gamma(k,s)|\HH|$ and a common intersection-closed pattern $\J\subseteq2^{[k]}\setminus\{[k]\}$ with the following properties. Each edge meets each part in exactly one vertex. Writing the parts as $X_1,\ldots,X_k$ and $e[I]=e\cap\bigcup_{i\in I}X_i$, for every $e\in\HH^*$,
\[
 \{\{i:e\cap f\cap X_i\ne\varnothing\}:f\in\HH^*,\ f\ne e\}=\J.
\]
For every $e\in\HH^*$ and every $I\in\J$, the set $e[I]$ is the exact core of an $s$-member sunflower whose edges all belong to $\HH^*$.
\end{theorem}

In the notation of O'Neill and Verstra\"ete\,\cite[Section~2.2 and Lemma~9]{ONeillVerstraete2021},
$d^*_{\HH^*}(D)$ is the largest size of a sunflower in $\HH^*$ with exact
core $D$. Their condition $d^*_{\HH^*}(e[I])\ge s$ is therefore the last
clause of Theorem~\ref{thm:furedi}. It is a core-degree condition, and all
three properties hold in the same subfamily $\HH^*$.

The next two lemmas use standard projection and missing-facet arguments
from the semilattice method; see F\"uredi and Kostochka\,
\cite[Remark~2 and equation~(4)]{FurediKostochka2023}. We record the form
needed for the parity chain.

\begin{lemma}[Projection bound]\label{lem:projection}
Let $k\ge3$. If $|\HH^*|>\binom n{k-2}$, then every $(k-2)$-subset of $[k]$ is contained in a member of its pattern $\J$.
\end{lemma}
\begin{proof}
Otherwise choose an uncovered color set $I$, $|I|=k-2$. The projection $e\mapsto e[I]$ is injective on $\HH^*$: two distinct edges with the same projection would have an intersection pattern containing $I$. But there are at most $\binom n{k-2}$ possible projections.
\end{proof}

\subsection{A chain of kernels}

\begin{lemma}[Parity-chain lemma]\label{lem:chain}
Let $k\ge3$ and let $\J\subseteq2^{[k]}\setminus\{[k]\}$ be intersection-closed. Suppose every $(k-2)$-subset of $[k]$ is contained in some member of $\J$. With $p$ and $h$ as above, $\J$ contains a chain
\[
 I_0\subset I_1\subset\cdots\subset I_{h-1},
 \qquad |I_j|=p+2j.
\]
In particular, the last member has size $k-2$.
\end{lemma}
\begin{proof}
Put
\[
 S=\{i\in[k]:[k]\setminus\{i\}\in\J\},\qquad R=[k]\setminus S,
\]
and consider the union-closed complement family
\[
 \mathcal L=\{[k]\setminus J:J\in\J\}.
\]
Every singleton $\{i\}$ with $i\in S$ lies in $\mathcal L$. Also every pair $\{i,j\}\subseteq R$ lies in $\mathcal L$: a member of $\J$ containing $[k]\setminus\{i,j\}$ cannot be $[k]$ or either of the two missing single-deletion facets, so must equal $[k]\setminus\{i,j\}$.

If $|R|\ge2$, start an ordering of $[k]$ with two points of $R$, followed by the remaining points in any order. Let $D_j$ be its first $2j$ points, for $1\le j\le h$. Each $D_j$ contains at least two points of $R$. Every subset of $R$ of size at least two is a union of pairs, not necessarily disjoint, and therefore belongs to $\mathcal L$. Adjoining the available singletons for the $S$-points of $D_j$ gives $D_j\in\mathcal L$.

If $|R|\le1$, use an ordering of $S$ instead. There are enough points because $|S|\ge k-1\ge k-p=2h$. The same first-$2j$ sets lie in $\mathcal L$ as unions of its singletons.

In either case $D_1\subset\cdots\subset D_h$ and $|D_j|=2j$. Their complements, taken in reverse order, form the desired chain in $\J$.
\end{proof}

\subsection{Embedding and the extremal bound}
\begin{lemma}[Embedding the recursive configuration]\label{lem:embedding}
Fix $k\ge3$ and its finite configuration $\T_k$. Set $v=|V(\T_k)|$ and $s=k(v+1)+1$. If $\HH^*$ satisfies Theorem~\ref{thm:furedi} for this $s$, and its pattern satisfies Lemma~\ref{lem:chain}, then $\HH^*$ contains a copy of $\T_k$.
\end{lemma}
\begin{proof}
Adjoin $I_h=[k]$ to the chain from Lemma~\ref{lem:chain}. Choose any witness edge $e\in\HH^*$ and realize the root as $C_0=e[I_0]$. We recursively realize the rooted-tree description of $\T_k$, maintaining two invariants: each realized node consists of $C_0$ and the pairs along its path from the root, and all distinct appended pairs are mutually disjoint and disjoint from $C_0$.

Suppose a node at level $j<h$ has been realized as $D=e'[I_j]$ for a witness edge $e'\in\HH^*$. It is the exact core of an $s$-member sunflower inside $\HH^*$. Choose one edge $f$ from this sunflower whose petal $f\setminus D$ avoids every vertex in every previously selected witness edge outside $D$. Its projection $f[I_{j+1}]$ is a child core; it adds precisely two new points. If $j+1=h$, it is the full leaf edge $f$. Repeat this operation for every required child and continue recursively.

To see that such an edge always exists, note that every nonroot node
introduces exactly one pair, so there are $(v-p)/2$ nonroot nodes. We select
at most one witness edge for each of them, together with the initial witness
edge. The union of all witnesses therefore has at most
\[
 k\bigl(1+(v-p)/2\bigr)\le k(v+1)<s
\]
vertices. Because the petals of a sunflower are pairwise disjoint, each forbidden vertex outside $D$ can block at most one of its $s$ petals. Hence an unblocked edge always exists. An earlier witness in this sunflower has a nonempty petal entirely in the forbidden set, so cannot be chosen again.

The new pair $f[I_{j+1}]\setminus D$ avoids $D$ and every earlier witness
vertex outside $D$. It therefore avoids the root and all earlier appended
pairs, which lie in those witnesses. This preserves both invariants.
Every new witness lies in $\HH^*$ and has the
same pattern $\J$, so the kernel property remains available at every depth.
The resulting leaf edges consist exactly of the prescribed root and their
successive new pairs, giving a copy of $\T_k$.
\end{proof}

\begin{corollary}\label{cor:extremal}
For each fixed $k\ge3$, there is a constant $A_k>0$ such that
\[
 \ex(n,\T_k)\le A_k\binom n{k-2}.
\]
\end{corollary}
\begin{proof}
Use $s$ from Lemma~\ref{lem:embedding} and set $A_k=\gamma(k,s)^{-1}$. If $|\HH|>A_k\binom n{k-2}$, its subhypergraph $\HH^*$ from Theorem~\ref{thm:furedi} has more than $\binom n{k-2}$ edges. Lemmas~\ref{lem:projection}, \ref{lem:chain}, and \ref{lem:embedding} then give a copy of $\T_k$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
A configuration containing an FC subconfiguration is FC: any union-closed extension contains that same subconfiguration and hence has an abundant point in its support. Corollaries~\ref{cor:patterns} and~\ref{cor:extremal} therefore give, for fixed $k\ge3$ and all sufficiently large $n$,
\[
 \FC(k,n)\le\ex(n,\T_k)+1
 \le1+\left\lfloor A_k\binom n{k-2}\right\rfloor
 =O_k(n^{k-2}).
\]
For $k=2$, Lemmas~\ref{lem:seeds} and~\ref{lem:weighted-transfer} give $\FC(2,n)=1$. Corollary~\ref{cor:elementary-all-k} gives the matching lower bound for every fixed $k$. Combining the two bounds proves the theorem.
\end{proof}

For $k\ge4$, the extremal order in Corollary~\ref{cor:extremal} also follows
from F\"uredi and Jiang\,\cite[Theorem~6.6]{FurediJiang2015}.
In their terminology, a $k$-uniform hypergraph is a \emph{$k$-tree} if its
edges can be ordered so that each edge meets the union of its predecessors
in a subset of one earlier edge. It is \emph{2-reducible} if every edge has
at least two vertices of degree one. The leaf edges of $\T_k$, ordered
depth first, form such a tree: their intersections are initial root-to-node
unions, and the last appended pair of each leaf belongs to no other edge.
A \emph{cross-cut} meets every edge in exactly one point. Any single root
point is a cross-cut of $\T_k$, so its minimum cross-cut size is one.
The cited theorem therefore gives $\ex(n,\T_k)=O_k(n^{k-2})$.
The proof above makes explicit the kernel chain and the choice of fresh
vertices in this particular application.

\begin{remark}[Scope]
All constants, including the size of $\T_k$ and the semilattice constant,
depend on $k$. The theorem concerns fixed uniformity; no uniform estimate
for growing $k$ follows. Frankl's conjecture for arbitrary union-closed
families remains open.
\end{remark}

\section{Sharp four-uniform refinements}
\label{sec:sunflower}
\subsection{The converse criterion and ambient points}
Poonen's theorem supplies the converse as well \cite{Poonen1992}; in the
formulation of \cite[Theorem~1.1]{PulajWood2025}, a configuration is FC exactly
when there is one nonzero nonnegative weight vector $w$ for which
$Q_w(\mathcal{B})\geq0$ holds for every admissible $\mathcal{B}$.
Applying that formulation to $\mathcal{A}$ gives the version used here, since
$\mathcal{A}\uplus\mathcal{B}=\mathcal{B}$ is equivalent to
\eqref{eq:admissibility}. Here $\uplus$ denotes pairwise union of members, and
$\varnothing\in\mathcal{A}$ gives the reverse containment. The upper-bound proof uses the sufficient direction. The converse is used
below in the higher-uniformity sunflower obstruction.

A positive weight certificate also extends to a larger ambient set by assigning zero to
new coordinates and applying the same outside-trace argument. Conversely,
a valid nonnegative weight certificate on an ambient set $V$ must vanish at
every unused coordinate $z$: the admissible family $2^{V\setminus\{z\}}$
has negative imbalance only at $z$.

\begin{lemma}[Unused ambient points]\label{lem:negative-padding}
If a nonempty configuration is Non-FC on its support, it remains Non-FC when
viewed inside a larger fixed ambient set under the convention that frequency
is measured on the original support. Moreover, its admissible negative
certificates may be extended to the larger ambient set with strict negativity
at every added coordinate.
\end{lemma}
\begin{proof}
The first assertion follows directly from the definition. For the certificate
assertion, tensor each admissible family in a negative certificate with the
full cube on the added points. Old imbalances are multiplied by the cube size,
and new imbalances are zero. For each new point $z$, the family of all ambient
subsets avoiding $z$ is admissible, since all generators avoid $z$. Its only
nonzero coordinate imbalance is strictly negative at $z$. Adding these rows
gives the assertion. For existence, form the finite integer matrix $D$ of all
admissible imbalance rows. Non-FC means that $Dw\ge0$, $w\ge0$,
$\sum_u w_u=1$ is infeasible, by Poonen's criterion. The finite theorem of
alternatives gives rational $\lambda\ge0$ with $\lambda^TD<0$ in every
coordinate; clearing denominators yields an integer negative certificate.
\end{proof}

Thus allowing the abundant point to lie anywhere in the fixed ambient set
gives the same FC threshold as requiring it to lie in the configuration's
support. A support-positive certificate forces a support point, whereas the
padding construction makes every ambient point scarce in a negative witness.
The configurations used for the finite numerical bounds in
Section~\ref{sec:finite} and Appendix~\ref{sec:consequences} span their
indicated ground sets.

\subsection{The sharp nine-petal threshold}

Vaughan's weighted and orbit arguments
\cite[Corollary~2.20 and Theorem~2.21]{Vaughan2004} prove that three triples
with a common element are FC. Deleting a core point does not directly
transfer this result to four-sets: different members of an extension
can merge under deletion and change point frequencies. We instead use
exact core traces.

Fix the sunflower \eqref{eq:sunflower-definition} and put
$R=P_1\sqcup\cdots\sqcup P_t$, so its support is $U=C\sqcup R$. We first
prove the positive direction of Theorem~\ref{thm:sunflower} for an arbitrary
admissible family. The proof then identifies the two kinds of negative rows
that make the threshold sharp. Figure~\ref{fig:sunflower} depicts the
configuration at the threshold.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=0.68cm,y=0.68cm,
  point/.style={circle,fill=black,inner sep=1.65pt},
  petal/.style={draw,rounded corners=5pt,fill=white,
    minimum width=0.9cm,minimum height=0.40cm,inner sep=0pt},
  every node/.style={font=\small}]
  \foreach \i/\xx/\yy in {1/-4/2.1,2/-2/3,3/0/3.5,4/2/3,5/4/2.1,6/4/-1.5,7/2/-2.8,8/-1/-3.1,9/-3.5/-1.8}{
    \draw[black!65,line width=0.45pt] (0,0) -- (\xx,\yy);
  }
  \foreach \i/\xx/\yy in {1/-4/2.1,2/-2/3,3/0/3.5,4/2/3,5/4/2.1,6/4/-1.5,7/2/-2.8,8/-1/-3.1,9/-3.5/-1.8}{
    \node[petal] (petal\i) at (\xx,\yy) {};
    \node[point] at (\xx-0.23,\yy) {};
    \node[point] at (\xx+0.23,\yy) {};
    \ifnum\i<6
      \node[above=3pt] at (petal\i.north) {$P_{\i}$};
    \else
      \node[below=3pt] at (petal\i.south) {$P_{\i}$};
    \fi
  }
  \node[draw,rounded corners=7pt,thick,fill=white,
    minimum width=1.45cm,minimum height=1.05cm,inner sep=0pt] at (0,0) {};
  \node at (0,0.46) {$C$};
  \node[point,label=above:$x$] at (-0.42,-0.40) {};
  \node[point,label=above:$y$] at (0.42,-0.40) {};
\end{tikzpicture}
\caption{The sunflower $\mathcal{S}_9$. The two core points $x,y$ belong to
every block; each displayed pair $P_i$ contributes the other two points of
$C\cup P_i$. Connecting lines indicate adjoining a petal to the common
core. There are twenty points and nine blocks.}
\label{fig:sunflower}
\end{figure}

For each exact core trace $c\subseteq C$, set
\[
 \mathcal{D}_c=\{S\subseteq R:c\cup S\in\mathcal{B}\}.
\]
Each slice is union-closed, and the full-core slice $\mathcal{D}_C$ is stable
under adjoining a whole petal. Define
\begin{equation}\label{eq:XYH}
 \mathcal{X}=\mathcal{D}_C\setminus\mathcal{D}_{\varnothing},\qquad
 \mathcal{Y}=\mathcal{D}_{\varnothing}\setminus\mathcal{D}_C,\qquad
 H=\sum_{c\subseteq C}\sum_{S\in\mathcal{D}_c}(|S|-t).
\end{equation}

Here $\mathcal Y$ is the excess of the empty-core slice over the full-core
slice. It does not count stability defects from all source traces in the
general lifting argument.

\begin{lemma}[Charging inequality]\label{lem:charging}
For every family admissible for $\mathcal{S}_t$,
\begin{equation}\label{eq:charging}
 H\geq\frac t3|\mathcal{Y}|-3|\mathcal{X}|.
\end{equation}
\end{lemma}
\begin{proof}
Fix $c\subseteq C$, $i\in\{1,\ldots,t\}$ and
$T\subseteq R\setminus P_i$. In this pair fibre the four local traces on
$P_i$ have contributions $-1,0,0,1$ to $|S\cap P_i|-1$. The sum over the
members present in the fibre is therefore
\begin{equation}\label{eq:fibre-sign}
 \ind_{T\cup P_i\in\mathcal{D}_c}
 -\ind_{T\in\mathcal{D}_c}.
\end{equation}
Let $n_c^+$ and $n_c^-$ count pairs $(i,T)$ for which this is $1$ and $-1$,
respectively. Since $|S|-t=\sum_i(|S\cap P_i|-1)$, we have the exact identity
\begin{equation}\label{eq:fibre-identity}
 H=\sum_{c\subseteq C}(n_c^+-n_c^-).
\end{equation}

\emph{Negative fibres.} Stability gives $n_C^-=0$. Fix one proper core trace
$c\subsetneq C$. A negative fibre has $T\in\mathcal{D}_c$ but
$V=T\cup P_i\notin\mathcal{D}_c$. Adjoining $C\cup P_i$ to $c\cup T$
shows that $V\in\mathcal{D}_C$. If also $V\in\mathcal{D}_{\varnothing}$,
then taking the union of $V$ with $c\cup T$ would put $V$ in
$\mathcal{D}_c$, a contradiction. Thus the map $(i,T)\mapsto V$ takes
negative fibres into $\mathcal{X}$.

For this fixed $c$ the map is injective. If two distinct petal directions
$i,j$ had the same image $V$, their lower endpoints would be
$V\setminus P_i$ and $V\setminus P_j$. Since the petals are disjoint, the
union of these endpoints is $V$, contradicting union closure of
$\mathcal{D}_c$. Equal directions have equal lower endpoints. Counting the
three proper core traces separately gives
\begin{equation}\label{eq:negative-charge}
 \sum_{c\subseteq C}n_c^-\leq3|\mathcal{X}|.
\end{equation}

\emph{Positive fibres.} A member $S\in\mathcal{Y}$ contains no whole petal:
otherwise adjoining its generator would put $S$ in $\mathcal{D}_C$.
For every $i$, let $T=S\setminus P_i$. Generator stability gives
$T\cup P_i=S\cup P_i\in\mathcal{D}_C$. On the other hand,
$T\notin\mathcal{D}_C$, because the union of $C\cup T$ with
$S\in\mathcal{B}$ would again put $S$ in $\mathcal{D}_C$.
Thus
\[
 (S,i)\longmapsto(i,S\setminus P_i)
\]
maps $\mathcal{Y}\times\{1,\ldots,t\}$ to positive fibres in the full-core
slice. A fibre retains its direction $i$. For fixed $(i,T)$, a preimage can
meet $P_i$ in only the empty set or one of its two singletons. Hence every
image has at most three preimages and
\begin{equation}\label{eq:positive-charge}
 t|\mathcal{Y}|\leq3n_C^+.
\end{equation}
Combining \eqref{eq:fibre-identity}--\eqref{eq:positive-charge}, and discarding
the other nonnegative positive-fibre counts, proves \eqref{eq:charging}.
\end{proof}

\begin{proposition}\label{prop:weights}
Give weight $a\geq0$ to each core point and weight $1$ to each petal point.
For every admissible family,
\begin{equation}\label{eq:weighted-charging}
 Q_a(\mathcal{B})\geq
 (a-3)|\mathcal{X}|+\left(\frac t3-a\right)|\mathcal{Y}|.
\end{equation}
Consequently these weights certify FC whenever $3\leq a\leq t/3$.
\end{proposition}
\begin{proof}
The total weight is $2a+2t$. Decomposing by exact core trace gives
\begin{align*}
 Q_a(\mathcal{B})
 &=\sum_{c\subseteq C}\sum_{S\in\mathcal{D}_c}
       \bigl(a(|c|-1)+|S|-t\bigr)\\
 &=H+a\bigl(|\mathcal{D}_C|-|\mathcal{D}_{\varnothing}|\bigr)
  =H+a(|\mathcal{X}|-|\mathcal{Y}|).
\end{align*}
Apply Lemma~\ref{lem:charging} and then Lemma~\ref{lem:weighted-transfer}.
\end{proof}

In particular, at $t=9$ one may take $a=3$, yielding
\begin{equation}\label{eq:nine-weight}
 \sum_{B\in\mathcal{B}}
 \bigl(3|B\cap C|+|B\setminus C|-12\bigr)\geq0.
\end{equation}
These symmetric weights certify the inequality for every admissible
family, without any invariance assumption on the family.

To prove sharpness, apply the coatom construction
\eqref{eq:coatom-template} to $\mathcal{S}_t$. A core coatom has its upward
part precisely when the full core and at least one whole petal are present;
there are $4^t-3^t$ such petal traces. A petal coatom has its upward part when
the whole corresponding four-set is present. Counting the two disjoint parts
gives the individual rows
\begin{equation}\label{eq:coatom-rows}
\begin{array}{c|ccc}
z\in C & u=z & u\in C\setminus\{z\} & u\in R\\ \hline
\rho_u(\mathcal{E}_z)&-4^t-3^t&4^t-3^t&3^{t-1}
\end{array}
\end{equation}
and, for $z\in P_i$,
\begin{equation}\label{eq:petal-coatom-rows}
 \rho_u(\mathcal{E}_z)=
 \begin{cases}
 -7\cdot4^{t-1},&u=z,\\
 4^{t-1},&u\in(C\cup P_i)\setminus\{z\},\\
 0,&u\in R\setminus P_i.
 \end{cases}
\end{equation}
For example, the lower cube in a petal coatom has size $8\cdot4^{t-1}$;
the upward part has size $4^{t-1}$. Their difference gives the diagonal
entry, and the remaining coordinates of its four-set occur in every member
of the upward part.

Summing separately over core and petal coatoms gives
\begin{equation}\label{eq:coatom-sums}
\begin{array}{c|cc}
 &\text{each core coordinate}&\text{each petal coordinate}\\ \hline
\sum_{z\in C}\rho(\mathcal{E}_z)&-6\cdot3^{t-1}&2\cdot3^{t-1}\\
\sum_{z\in R}\rho(\mathcal{E}_z)&2t\cdot4^{t-1}&-6\cdot4^{t-1}
\end{array}.
\end{equation}
Multiply each core row by $6t\,4^{t-1}$ and each petal row by
$(t+9)3^{t-1}$. At a core coordinate the resulting imbalance is
$2t\,12^{t-1}(t-9)$; at a petal coordinate it is
$6\,12^{t-1}(t-9)$. Both are strictly negative for $1\leq t\leq8$.
Lemma~\ref{lem:negative-certificate} supplies a Non-FC extension. Together
with Proposition~\ref{prop:weights}, this proves
Theorem~\ref{thm:sunflower}.

\begin{lemma}[Symmetric weights]\label{rem:symmetric-cone}
Give nonnegative weights $a,b$, not both zero, to each core point and each
petal point, respectively. These weights give nonnegative share on every
admissible family for $\mathcal S_t$ if and only if
\[
 b>0,\qquad 3b\le a\le tb/3.
\]
At nine petals the sole symmetric ratio is $a:b=3:1$. Both coefficients in
Lemma~\ref{lem:charging} are attained by admissible families.
\end{lemma}
\begin{proof}
For a core coatom, \eqref{eq:coatom-rows} requires $a\le tb/3$; for a
petal coatom, \eqref{eq:petal-coatom-rows} requires $a\ge3b$.
Since the weights are nonzero, these inequalities imply $b>0$.
Scaling Proposition~\ref{prop:weights} proves sufficiency.
For the sharpness of the two coefficients, the coatom families give
\[
 (|\mathcal X|,|\mathcal Y|,H)=
 \begin{cases}
 (0,3^t,t3^{t-1}),&\mathcal B=\mathcal E_x,\ x\in C,\\
 (4^{t-1},0,-3\cdot4^{t-1}),&\mathcal B=\mathcal E_z,\ z\in R.
 \end{cases}
\]
At $t=9$ both families also have $Q_3=0$. Thus the two multiplicity bounds
meet at nine petals and are separately sharp.
\end{proof}

\subsection{The sharp robust threshold}

Ordinary FC certification and robust certification have different thresholds
for this sunflower. We use the half-imbalance normalization of
\eqref{eq:share}. Write $E_i=C\cup P_i$ and, for an admissible family on $U$,
put
\[
 x_{E_i}^{U}(\mathcal B)
 =|\{A\subseteq U\setminus E_i:A\notin\mathcal B,
                    \ A\cup E_i\in\mathcal B\}|,
 \qquad Z=\sum_{i=1}^t x_{E_i}^{U}(\mathcal B).
\]
Thus robustness asks for nonnegative, nonzero weights $w$ and $\delta>0$
with $Q_w(\mathcal B)\ge\delta Z$ for every admissible $\mathcal B$.

\begin{proposition}\label{prop:robust-sunflower}
For a positive integer $t$, the sunflower $\mathcal S_t$ is robustly FC
if and only if $t\ge10$. For $t>9$, a certificate gives each core point
weight $t+3$, each petal point weight $4$, and has robustness constant
$(t-9)/t$.
\end{proposition}
\begin{proof}
Put $X=|\mathcal X|$, $Y=|\mathcal Y|$, and
$N^{\pm}=\sum_{c\subseteq C}n_c^{\pm}$.
Equations~\eqref{eq:fibre-identity}, \eqref{eq:negative-charge} and
\eqref{eq:positive-charge} give
\[
 N^-\le3X,\qquad tY\le3N^+,\qquad
 Q_q(\mathcal B)=q(X-Y)+N^+-N^-.
\]
Here $Q_q$ gives each core point weight $q$ and each petal point weight one.
For $q\ge0$, it follows that
\[
 Q_q(\mathcal B)\ge(q-3)X+(1-3q/t)N^+.
\]
We also have the boundary estimate
\begin{equation}\label{eq:sunflower-new-boundary}
 Z\le tX+N^+.
\end{equation}
Indeed, a source $A$ counted by $x_{E_i}^{U}$ is disjoint from $C\cup P_i$.
If $A\cup C$ is present, then $A\in\mathcal X$; each such $A$ is counted
in at most $t$ directions. If $A\cup C$ is absent, it is the empty endpoint
of a positive $P_i$ fibre in the full-core slice, since $A\cup E_i$ is
present. The direction and fibre determine $A$ uniquely by deleting $C$.
The two cases prove \eqref{eq:sunflower-new-boundary}.

Take $q=(t+3)/4$ and $\delta=(t-9)/(4t)$. Then
$q-3=t\delta$ and $1-3q/t=\delta$, so for $t>9$,
\[
 Q_q(\mathcal B)\ge\delta(tX+N^+)\ge\delta Z.
\]
Scaling weights and $\delta$ by four gives the stated certificate.

For necessity, $t\le8$ is excluded by Theorem~\ref{thm:sunflower}.
Suppose a robust certificate exists for $t=9$. Average its weights over
core permutations, petal permutations and swaps within petals. For each
admissible family, applying the original inequality to its permuted copies
shows that averaging preserves the same $\delta$, since $Z$ is invariant
under these permutations. The averaged weights are nonnegative and nonzero,
with weight $a$ on each core point and $b$ on each petal point.
Robustness implies nonnegative share. The coatom constraints in
Lemma~\ref{rem:symmetric-cone} therefore give
$3b\le a\le tb/3$. At $t=9$, this forces $a=3b$ and $b>0$.

Fix $z\in P_1$ and consider the petal coatom
\[
 \mathcal B_z=2^{U\setminus\{z\}}
       \cup\{A\subseteq U:E_1\subseteq A\}.
\]
It is admissible by \eqref{eq:coatom-template}. By
\eqref{eq:petal-coatom-rows} and the half-imbalance normalization,
\[
 Q_{(a,b)}(\mathcal B_z)=(a-3b)4^{t-1}=0.
\]
Nevertheless $x_{E_1}^{U}(\mathcal B_z)=0$ and, for $j\ne1$,
\[
 x_{E_j}^{U}(\mathcal B_z)=4^{t-2}.
\]
To see the latter equality, a boundary source disjoint from $E_j$ must
contain all of $P_1$: it is absent precisely when it contains $z$, and its
union with $E_j$ contains $E_1$ precisely when it contains the other point
of $P_1$ as well. Its traces on the remaining $t-2$ petals are arbitrary.
Thus $Z=(t-1)4^{t-2}>0$ at $t=9$, contradicting $Q\ge\delta Z$.
\end{proof}

\subsection{The asymptotic coefficient}
\label{sec:extremal}

The vertex-link argument in Appendix~\ref{app:elementary} gives a
smaller asymptotic constant when the elementary triple bound is replaced by
the theorem of Chung and Frankl.

\begin{corollary}\label{cor:asymptotic-refinement}
As $n\to\infty$,
\begin{equation}\label{eq:asymptotic-refinement}
 \FC(4,n)\leq(18+o(1))n^2.
\end{equation}
\end{corollary}
\begin{proof}
Let $f(N,3,1,k)$ be the maximum number of triples on $N$ points containing
no $k$-petal sunflower whose core has size exactly one. For fixed odd
$k\geq3$, Chung and Frankl\,\cite[Theorem~1.1]{ChungFrankl1987} prove
\[
 f(N,3,1,k)=k(k-1)N+O_k(1)
 \qquad\left(N>\frac{k(k-1)(5k+2)}2\right).
\]
In particular, their theorem applies for $N>1692$ when $k=9$ and gives
$f(N,3,1,9)=72N+O(1)$. In the notation of
Frankl and F\"uredi\,\cite[Definition~2.1 and pp.~229--230]{FranklFuredi1987},
the coefficient is $\phi(2,9)=9\cdot8$. Here $\phi(2,9)$ forbids
nine-edge sunflowers with \emph{any} core: both a nine-edge matching and a
nine-edge star. This differs from the prescribed one-point core in $f$.
The graph $K_9\sqcup K_9$ attains $72$ edges, with maximum degree and
matching number both eight. Only the leading term of the triple-star bound
is used here.

If $\mathcal H\subseteq\binom{[n]}4$ is Non-FC, it contains no
$\mathcal S_9$. Each vertex link $L_v$ therefore avoids the corresponding
one-core triple sunflower: adjoining $v$ would recover $\mathcal S_9$.
Consequently
\[
 4|\mathcal H|=\sum_{v=1}^n|L_v|
 \leq n f(n-1,3,1,9)=(72+o(1))n^2.
\]
The error term depends only on the common ambient size $n-1$, so the bound
holds uniformly for all links. Division by four and addition of one for
the FC threshold give \eqref{eq:asymptotic-refinement}.
\end{proof}

The linear coefficient $72$ is sharp for the separate triple-link problem.
For disjoint nine-point sets $A_1,A_2\subseteq[N]$, take every triple
containing at least two points of some $A_i$ and no point of $A_{3-i}$.
There are $72(N-18)+168$ triples. The link of a point outside $A_1\cup A_2$
is $K_9\sqcup K_9$; the link of a point in $A_i$ has the eight-point
vertex cover $A_i\setminus\{v\}$. Every link therefore has matching number
at most eight. This is the $k=9$ instance of
\cite[Example~1]{ChungFrankl1987}.
Sharpness of this link bound does not establish optimality of the
coefficient $18$ for four-uniform families. The explicit upper estimate in
Theorem~\ref{thm:quadratic} remains available throughout $n\geq20$.

\subsection{An obstruction in higher uniformity}
For a fixed sunflower size, the relevant extremal order already appears in
Duke and Erd\H{o}s\,\cite[Section~4, (7)]{DukeErdos1977} and the work of
Frankl and F\"uredi\,\cite[Theorems~2.1 and~4.1]{FranklFuredi1985}.
See \cite[Section~2]{FranklFuredi1987} and the more recent bounds in
\cite[Theorem~1.2(ii)]{BDST2021} and \cite[Theorem~1]{BBS2023}.

The pair-petal argument does not extend merely by enlarging the core or
the petals.  The following obstruction is uniform in the number of petals
and is proved without enumeration.

\begin{proposition}\label{con-sunflower-obstruction}
Let $C,P_1,\ldots,P_t$ be pairwise disjoint finite sets, with
$|C|=c\ge0$, $|P_i|=p\ge1$ and $t\ge1$, and put
\[
 \mathcal S=\{C\cup P_i:1\le i\le t\}.
\]
If $c\ge3$ or $p\ge3$, then $\mathcal S$ is Non-FC.
Consequently, no $k$-uniform sunflower is FC when $k\ge5$.
\end{proposition}

\begin{proof}
Put $U=C\cup P_1\cup\cdots\cup P_t$ and $N=c+pt$.
By the necessity direction of Poonen's criterion
\cite{Poonen1992,PulajWood2025}, if $\mathcal S$ were
FC there would be nonnegative weights $w_u$, not all zero, such that
\begin{equation}\label{con-necessary-weights}
 \sum_{u\in U}w_u\rho_u(\mathcal B)\ge0,
 \qquad
 \rho_u(\mathcal B)=2|\{A\in\mathcal B:u\in A\}|-|\mathcal B|,
\end{equation}
for every admissible family $\mathcal B\subseteq2^U$.
Average a feasible vector over the automorphism group of the sunflower,
as in Pulaj and Wood\,\cite[Theorem~3.1]{PulajWood2025}.
The feasible cone is convex and invariant under this group, so the
average remains feasible and nonzero.  We may therefore take weight $a$
on each core point and weight $b$ on each petal point.  If $c=0$, only
$b$ is present.

For a $d$-set $D$, $d\ge3$, choose distinct $u,v\in D$ and define
\[
 \mathcal A_d(D)=\{\varnothing,\{u\},\{v\},\{u,v\},D\}.
\]
This five-set family is union-closed, contains $D$, and satisfies
\begin{equation}\label{con-five-set}
 \sum_{A\in\mathcal A_d(D)}(2|A|-d)=8-3d<0.
\end{equation}
Here products of families on disjoint sets mean all unions of one member
from each factor.

First suppose $p\ge3$.  The product family
\[
 \mathcal B=2^C\times\prod_{i=1}^t\mathcal A_p(P_i)
\]
is union-closed.  Union with a generator sets its core and one petal
factor to their full values, so $\mathcal B$ is admissible.  Its total
core imbalance is zero, while its total petal imbalance is
\[
 t\,2^c5^{t-1}(8-3p)<0.
\]
Equation~\eqref{con-necessary-weights} forces $b=0$.  If $c=0$, this
already contradicts the choice of weights.  Otherwise fix $z\in C$ and
consider
\[
 \mathcal B_z=2^{U\setminus\{z\}}\cup
 \{A\subseteq U:C\cup P_i\subseteq A\text{ for some }i\}.
\]
This is an admissible family.  The two displayed parts are disjoint, and
the second has cardinality
\[
 h=2^{pt}-(2^p-1)^t.
\]
The sum of its core-coordinate imbalances is $ch-2^{N-1}<0$:
indeed $h<2^{pt}$ and $c\le2^{c-1}$ for every integer $c\ge1$.
As $b=0$, inequality~\eqref{con-necessary-weights} now forces $a=0$.

It remains to consider $c\ge3$ and $p\in\{1,2\}$.  The admissible
product family
\[
 \mathcal A_c(C)\times2^{P_1\cup\cdots\cup P_t}
\]
has zero petal imbalance and total core imbalance
$(8-3c)2^{pt}<0$.  Thus $a=0$.  Fix $z\in P_i$ and take
\[
 \mathcal B_z=2^{U\setminus\{z\}}\cup
 \{A\subseteq U:C\cup P_i\subseteq A\}.
\]
The lower cube and upset are disjoint.  Their union is union-closed and
stable under every generator: the other generators avoid $z$, and union
with $C\cup P_i$ enters the upset.  Its total petal imbalance is
\[
 p\,2^{N-c-p}-2^{N-1}
 =2^{N-c-p}\bigl(p-2^{c+p-1}\bigr)<0.
\]
Together with $a=0$, this forces $b=0$, again a contradiction.
Since $c+p\ge5$ implies $c\ge3$ or $p\ge3$, the final assertion follows.
A degenerate sunflower consisting of a single $k$-set is also covered by
taking empty core and one petal.
\end{proof}

Thus the higher-uniformity argument requires patterns other than single
sunflowers. The nested configurations of Section~\ref{sec:robust-lifting}
provide such patterns.

\section{The exact threshold on nine points}
\label{finite-section}
\label{sec:finite}

On nine points, an explicit negative certificate and a complete
computer-assisted classification on smaller ground sets determine the
threshold exactly. We give the reduction from that classification to the
nine-point theorem below.

\begin{theorem}[Restatement of Theorem~\ref{thm:finite-main}]\label{finite-main}
Every family of sixteen distinct four-subsets of $[9]$ is FC, and there is a
family of fifteen distinct four-subsets of $[9]$ which is not FC.  Consequently,
\[
\FC(4,9)=16.
\]
\end{theorem}

Throughout this section, a string such as $1237$ denotes the set
$\{1,2,3,7\}$. As in Section~\ref{sec:certificate-principles}, the
restriction $\mathcal A[U]=\{A\in\mathcal A:A\subseteq U\}$ retains
precisely the blocks contained in $U$. FC is preserved on adjoining
blocks or enlarging the ambient ground set.  Thus every subfamily and every
restriction of a Non-FC family is Non-FC.  This monotonicity is the reason
that classifications on seven and eight points suffice for the upper bound.

\subsection{A fifteen-block obstruction}
\label{finite-lower-section}
Let
\begin{equation}\label{finite-L}
\begin{split}
\mathcal L=\{&1237,1247,1347,2347,\quad
1589,2589,3589,4589,\\
&1689,2689,3689,4689,\quad 5689,5789,6789\}.
\end{split}
\end{equation}
The first four blocks are $\{7\}\cup T$ for
$T\in\binom{\{1,2,3,4\}}3$.  The other eleven are obtained by adjoining
$\{8,9\}$ to the eight edges between $\{1,2,3,4\}$ and $\{5,6\}$ and to
the three edges of the triangle on $\{5,6,7\}$.

For $1\le i\le7$, put
$\mathcal K_i=\{A\in\mathcal L:i\in A\}$, and put
$\mathcal K_8=\mathcal K_9=\{589,689\}$.  Define
\begin{equation}\label{finite-auxiliary}
\mathcal B_i=2^{[9]\setminus\{i\}}\cup\uparrow\mathcal K_i,
\qquad
\uparrow\mathcal K_i
 =\{S\subseteq[9]:K\subseteq S\text{ for some }K\in\mathcal K_i\}.
\end{equation}
These families are union-closed: a union either still avoids $i$, or contains
a member of $\mathcal K_i$.  They are also stable under union with every
member of $\mathcal L$.  Indeed, if a generator contains $i$, it belongs to
$\mathcal K_i$ when $i\le7$, and it contains $589$ or $689$ when $i=8,9$.
If the generator avoids $i$, stability follows directly from
\eqref{finite-auxiliary}.  Thus each $\mathcal B_i$ is admissible for
$\mathcal L$ in the sense of Lemma~\ref{lem:negative-certificate}.

Write $\rho_j(\mathcal B)=2|\{B\in\mathcal B:j\in B\}|-|\mathcal B|$.
The sizes of the nine families are
\[
(356,356,356,356,319,319,369,352,352),
\]
and their imbalance matrix $R_{ij}=\rho_j(\mathcal B_i)$ is
\begin{equation}\label{finite-matrix}
\setlength{\arraycolsep}{3pt}
R=\begin{pmatrix}
-156&26&26&26&12&12&52&36&36\\
26&-156&26&26&12&12&52&36&36\\
26&26&-156&26&12&12&52&36&36\\
26&26&26&-156&12&12&52&36&36\\
1&1&1&1&-193&1&1&63&63\\
1&1&1&1&1&-193&1&63&63\\
39&39&39&39&11&11&-143&33&33\\
0&0&0&0&32&32&0&-160&96\\
0&0&0&0&32&32&0&96&-160
\end{pmatrix}.
\end{equation}
A machine-readable copy of $R$ and its multipliers is stored in
\path{fc49/data/lower15.json}. These are counts in the explicitly specified
families \eqref{finite-auxiliary}.  For example, the first family has $256$ members
avoiding~1 and $100$ containing~1, giving $R_{11}=100-256=-156$.
All entries can equivalently be obtained from
\[
R_{ij}=\sum_{S\subseteq[9]}
 \bigl(2\mathbf1_{j\in S}-1\bigr)
 \mathbf1_{\{i\notin S\}\,\text{or}\,\{\exists K\in\mathcal K_i:K\subseteq S\}}.
\]
For the positive integer vector
$\lambda=(3,3,3,3,13,13,5,35,35)^{\mathsf T}$, multiplication gives
\begin{equation}\label{finite-dual}
\lambda^{\mathsf T}R
=(-13,-13,-13,-13,-57,-57,-65,-5,-5).
\end{equation}
Every coordinate is negative.  Lemma~\ref{lem:negative-certificate} proves
that $\mathcal L$ is not FC, and hence $\FC(4,9)\ge16$.

The same admissible families give an explicit extension, with the tag
multiplicities chosen below.
Let $\mathcal C$ be the union closure of
$\mathcal L\cup\{\varnothing\}$.  It has $100$ members and
\[
\rho(\mathcal C)=(4,4,4,4,26,26,6,88,88).
\]
Choose disjoint tag classes $Y_1,\ldots,Y_9$, disjoint from $[9]$, of sizes
$k=(3,3,3,3,15,15,5,41,41)$, and let $Y=\bigcup_iY_i$.  The family
\begin{equation}\label{finite-tagged-extension}
\begin{split}
\mathcal F={}&\mathcal C
 \cup\{S\cup\{y\}:y\in Y_i,\ S\in\mathcal B_i,\ 1\le i\le9\}\\
 &\cup\{S\cup T:S\subseteq[9],\ T\subseteq Y,\ |T|\ge2\}
\end{split}
\end{equation}
is union-closed by the tagged construction in
Lemma~\ref{lem:negative-certificate}.  The fibres with at least two tags
contribute zero to each original-coordinate imbalance.  Therefore
\[
\rho(\mathcal F)|_{[9]}=\rho(\mathcal C)+kR
=(-5,-5,-5,-5,-31,-31,-55,-49,-49).
\]
Moreover, $|Y|=129$ and
\[
|\mathcal F|=100+\sum_i k_i|\mathcal B_i|
       +512(2^{129}-130)=2^{138}-21909.
\]
Thus \eqref{finite-tagged-extension} witnesses the scarcity of all nine
original elements in an extension of $\mathcal L$. For $y\in Y_i$, the
fibres with at least two tags contain $y$ in $512(2^{128}-1)$ members,
and its singleton-tag fibre has $|\mathcal B_i|$ members. Hence
\[
\rho_y(\mathcal F)=2\bigl(512(2^{128}-1)+|\mathcal B_i|\bigr)
 -(2^{138}-21909)=20885+2|\mathcal B_i|>0.
\]
All $129$ tag points are therefore abundant.

\subsection{Exact certificates for the finite classification}
\label{finite-certificate-section}
Pulaj\,\cite[Algorithm~1 and Theorem~4]{PulajCutting2020} developed a
cutting-plane algorithm for deciding FC status through Poonen's inequalities.
Mari\'c, Vu\v{c}kovi\'c and \v{Z}ivkovi\'c\,\cite[Theorems~1--2 and
Section~7.3]{MaricVuckovicZivkovic2019} used weighted shares, negative
witnesses and containment coverage in their formally verified six-point
classification. Their general negative-certificate criterion is recalled in
Lemma~\ref{lem:negative-certificate}. Here positive certificates are checked
by the integer-flow procedure described below.

The classification uses two kinds of proof object.  A negative record gives
actual admissible families and a nonnegative integer combination with
strictly negative imbalance, as above.  Their union closure, generator
stability and integer sums are checked directly.  A positive record gives
nonnegative integer weights and a finite decision tree certifying the
hypothesis of Lemma~\ref{lem:weighted-transfer}.

Fix generators $\mathcal A\subseteq2^{[n]}$, weights $w_i\ge0$ with
$W=\sum_iw_i>0$, and
\[
q(S)=2\sum_{i\in S}w_i-W.
\]
Thus $\sum_{S\in\mathcal B}q(S)=2Q_w(\mathcal B)$; the verifier
uses the doubled share to keep every calculation integral.

A tree node specifies families $F,Z\subseteq2^{[n]}$ forced present and
absent, respectively.  Initially both are empty.  If a subset $s$ is forced
present, let $\mathcal C$ be the union closure of
$\mathcal A\cup\{\varnothing\}$ and replace $F$ by
\begin{equation}\label{finite-forced-closure}
F\cup\{s\cup c:c\in\mathcal C\}
 \cup\{s\cup c\cup t:c\in\mathcal C,\ t\in F\}.
\end{equation}
All inserted sets are necessary consequences of admissibility.  Inductively,
$F$ is itself union-closed and generator-stable; formula
\eqref{finite-forced-closure} preserves these properties.  A node with
$F\cap Z\ne\varnothing$ is contradictory and may be closed.

An ordinary branch on an undecided subset $s$ checks both alternatives
$s\in\mathcal B$ and $s\notin\mathcal B$.  A symmetry branch uses the group
of coordinate permutations preserving $\mathcal A$, $w$, $F$ and $Z$.
Let $O$ be the orbit of $s$.  Its children force $s$ present and force all
of $O$ absent, respectively.  These alternatives cover all admissible
families up to the permitted symmetries: a family meeting $O$ can be
transported to one containing $s$, with its share and current decisions
unchanged. The verifier computes the group preserving the generators and
weights and checks invariance of the current forced families.

The remaining leaves are certified by integer flows.  Put
\[
N_-=-\sum_{q(S)<0}q(S),\qquad M=1+\sum_{S\subseteq[n]}|q(S)|.
\]
Construct a network with source $a$, sink $b$ and a vertex for every subset
$S\subseteq[n]$.  Insert arcs $a\to S$ of capacity $-q(S)$ when $q(S)<0$,
and $S\to b$ of capacity $q(S)$ when $q(S)>0$.  The following arcs have
capacity $M$:
\begin{itemize}
\item $a\to S$ for $S\in F$, and $S\to b$ for $S\in Z$;
\item $S\to S\cup A$ for every generator $A\in\mathcal A$;
\item $S\to S\cup t$ for every subset $t$ forced present at an earlier
branch.
\end{itemize}
Self-loops may be omitted.  Every admissible $\mathcal B$ consistent with
the node defines a cut whose source side is $\{a\}\cup\mathcal B$.
It crosses none of the capacity-$M$ arcs, and its capacity is exactly
\begin{equation}\label{finite-cut}
N_-+\sum_{S\in\mathcal B}q(S).
\end{equation}
An integer flow of value at least $N_-$ therefore proves nonnegative share
for every such $\mathcal B$.  In particular, an exactly computed maximum
flow meeting this bound certifies the leaf. The decision-tree files store
branch and leaf tokens, not flow vectors: the supplied verifier rebuilds
each leaf network and computes the flow using its exact integer
implementation of Dinic's algorithm\,\cite{Dinic1970}. Union constraints
involving two undecided subsets need not all be encoded: every admissible
family still defines a cut of the form \eqref{finite-cut}, so omitting these
constraints only weakens the bound.

Checking both children at each branch and the stated condition at each leaf
proves that every admissible family has nonnegative share.  By
Lemma~\ref{lem:weighted-transfer}, the generator family is FC.  Replay
also rejects invalid splits, false contradiction leaves, unknown tokens,
truncated trees and trailing tokens. The largest permitted dimension is
$n=9$. The main nine-point driver and checker permit individual integer
weights up to $10^4$; the foundation and compact checkers use the narrower
limit $10^3$. Thus the uniform bounds $W\le90000$ and $M\le46080001$
cover all four implementations; the implementation uses exact integers,
with $64$-bit capacities and flow totals.  Numerical optimization output
and the search procedure that originally found a tree are not used in
this verification.

\subsection{Complete generation on seven and eight points}
\label{finite-generation}
Configurations are identified up to permutations of a fixed ambient ground
set, including unused points.  Their canonical representatives are obtained
by ordering vertices by degree, trying every permutation within each
equal-degree class, and selecting the least resulting block mask.  Blocks
are ordered by the numerical values of their subset masks
$\sum_{i\in A}2^{i-1}$.  Any isomorphism preserves vertex degrees, so two
configurations have the same representative precisely when they are
isomorphic.  In particular, unused vertices are retained in the degree-zero
class.

On seven points, start with the empty family and add every missing four-set
to every retained Non-FC representative.  Discard an augmentation only when
one of its one-block deletions is already FC; classify each remaining orbit
by a positive or negative certificate.  This procedure is exhaustive by
induction: every Non-FC family has only Non-FC one-block deletions, so one
of its parents was retained and generates it. At each step, the generated
representatives are compared with the certificate records.
This hereditary enumeration has the same underlying principle as
Pulaj and Wood\,\cite[Algorithm~1 and Lemma~2.1]{PulajWood2025}; the
canonicalization and certificate implementation used here are described above.

The outcome is Table~\ref{finite-table-seven}.  Expanding the $309$
negative representatives under all seven-point permutations, and adding
the empty family, gives $665022$ labelled Non-FC families.  This table is
regenerated from the certificates and gives membership tests for
seven-point restrictions.
In particular, it re-establishes the known value $\FC(4,7)=10$
of Pulaj and Wood\,\cite[Theorem~2.2]{PulajWood2025}.

For eight points, an $m$-block Non-FC family has a minimum-degree vertex
$v$ of degree $d\le\lfloor m/2\rfloor$.  Deleting $v$ leaves a Non-FC
seven-point family with $m-d$ blocks.  For each possible such base, try
every $d$-element selection from the $35$ triples on the other seven
points, adjoining $v$ to each triple.  During the recursion discard a
branch only if a seven-point restriction is FC or the remaining choices
cannot give every old vertex degree at least $d$.  Both are necessary
conditions for a Non-FC completion with $v$ of minimum degree.  Thus the
procedure generates every Non-FC eight-point orbit; canonicalization only
removes duplicates.

The equality $\FC(4,8)=12$ is due to Pulaj and Wood
\cite[Theorem~2.3]{PulajWood2025}. The certificates used here re-establish
it together with the boundary classification needed in the next step.

\begin{proposition}\label{finite-eight}
There are exactly three Non-FC eleven-block configurations on eight
points, up to isomorphism, and $\FC(4,8)=12$.
\end{proposition}
\begin{proof}
The exhaustive generation just described yields $1862$ candidate orbits
at eleven blocks.  Exactly $1859$ have positive certificates; the other
three have negative certificates.  In subset-mask notation their block
lists are
\[
\begin{split}
&(201,202,204,209,210,212,225,226,228,232,240),\\
&(15,46,209,210,212,216,225,226,228,232,240),\\
&(202,204,209,210,212,216,225,226,228,232,240).
\end{split}
\]
Every Non-FC twelve-block configuration would extend one of these three.
Trying all $3(70-11)=177$ additions gives $48$ orbits.  Of these, $47$
have an eleven-block deletion outside the three negative types and hence
are FC.  The one remaining orbit has a positive certificate.  This proves
the upper bound; the three negative eleven-block certificates give the
matching lower bound.
\end{proof}

The same eight-point generation at sizes $5$ through $10$ yields the raw
lists in Table~\ref{finite-table-eight}.  Let $\mathcal R_5$ be the raw
size-$5$ list with ten positively certified orbits removed.  For size~$6$,
first require every one-block deletion to lie in $\mathcal R_5$; this
leaves $3899$ cases, of which $425$ are removed by positive certificates.
The remaining list is $\mathcal R_6$.  For $7\le m\le10$, retain precisely
those raw size-$m$ candidates all of whose one-block deletions belong to
$\mathcal R_{m-1}$.  Inductively, $\mathcal R_m$ contains every Non-FC
$m$-block orbit.  Surviving these filters does not establish Non-FC status.

Among the $4837$ retained nine-block orbits, $4477$ contain one of $195$
positively certified seven-block patterns.  For each covered case the
coverage verifier reconstructs and records an actual seven-block subfamily
and an explicit permutation taking it to the positive pattern.  The other $360$
orbits have direct certificates: $308$ positive and $52$ negative.
All $825$ retained ten-block orbits have direct certificates: $812$ positive
and $13$ negative.  Consequently, if $\mathcal N_{8,m}$ denotes the
isomorphism classes of Non-FC $m$-block configurations on eight points,
\begin{equation}\label{finite-boundary-counts}
|\mathcal N_{8,9}|=52,\qquad
|\mathcal N_{8,10}|=13,\qquad
|\mathcal N_{8,11}|=3.
\end{equation}
The complete catalogue contains $68$ representatives. Its machine-readable
list is supplied in the code repository as \path{fc49/data/catalog8.txt}.
Expanding the three layers under all eight-point
permutations gives respectively $389480$, $68460$ and $10080$ labelled
configurations.  The verifier computes these expansions from the verified records.

\subsection{The final nine-point reduction}
\label{finite-final-reduction}
Suppose that $\mathcal G$ consists of sixteen four-subsets of $[9]$ and
has no FC vertex-deletion restriction.  If $d_i$ is the degree of $i$,
Proposition~\ref{finite-eight} gives
\[
16-d_i\le11,\qquad d_i\ge5.
\]
Since $\sum_i d_i=64$, the minimum degree $d_{\min}$ is $5$, $6$ or $7$.
Relabel a minimum-degree vertex as~$9$.  The blocks avoiding it form one
of the $68$ types in \eqref{finite-boundary-counts}, of size $16-d_{\min}$.
The remaining $d_{\min}$ blocks are $\{9\}\cup T$ for distinct triples
$T\in\binom{[8]}3$.

For each base the final enumeration considers all increasing
$d_{\min}$-element choices among these $56$ triples.  At a partial choice,
it uses only the following necessary conditions.
\begin{enumerate}
\item Every seven-point restriction must belong to the complete labelled
seven-point Non-FC table.  Of the $36$ restrictions, $28$ contain vertex~9
and can change; the other eight lie in the fixed Non-FC base.
\item Every eight-point restriction has at most eleven blocks.  At sizes
$9$, $10$ or $11$, it must belong to the corresponding labelled expansion
of \eqref{finite-boundary-counts}.  The restriction avoiding~9 is fixed;
the other eight are updated after every choice. Restrictions with fewer
than nine blocks are unconstrained by this second rule.
\item Every vertex must finish with degree at least $d_{\min}$ and at most
$64-8d_{\min}$.  For an old vertex $i$, let $h_i$ be its current degree and
$r$ the number of triples still to choose.  If $c_i$ available triples
contain $i$ and $e_i$ avoid it, its final degree lies in
\[
[h_i+\max(0,r-e_i),\ h_i+\min(r,c_i)].
\]
This interval must meet $[d_{\min},64-8d_{\min}]$.
\end{enumerate}
The upper degree bound follows because each of the other eight vertices
has degree at least $d_{\min}$.  The interval bounds follow by choosing at
most $c_i$ containing triples and at most $e_i$ avoiding triples.  Each
rejection is therefore justified for a completion satisfying the stated
hypotheses.  In particular, any configuration with all vertex-deletion
restrictions Non-FC would survive along its complete increasing sequence
of incident triples.

\begin{table}[htbp]
\centering
\caption{Final exhaustive augmentation from all $68$ bases.  A survivor
would be a complete sixteen-block configuration passing the necessary
restriction and minimum-degree conditions.}
\label{finite-table-final}
\begin{tabular}{lrr}
\toprule
Pruning rules & Visited states & Survivors\\
\midrule
All stated rules & 253611 & 0\\
Without seven-point tests & 714494 & 0\\
Without interim degree tests & 364570 & 0\\
\bottomrule
\end{tabular}

\end{table}

The exhaustive computation gives Table~\ref{finite-table-final}.  In the
last row the actual minimum-degree condition is still checked on completed
choices.  The two additional traversals confirm the zero-survivor result
when each of these pruning mechanisms is separately removed.

\begin{proof}[Proof of Theorem~\ref{finite-main}]
A Non-FC sixteen-block family would have only Non-FC restrictions, so the
preceding reduction places it among the final augmentations.  The complete
zero-survivor enumeration excludes every such augmentation.  Thus every
sixteen-block family is FC.  The family $\mathcal L$ in
\eqref{finite-L}, with certificate \eqref{finite-dual}, gives the matching
lower bound.
\end{proof}

The reduction proves slightly more: every sixteen-block configuration on
nine points has an FC restriction obtained by deleting a vertex.  In
particular, the upper bound uses only positively certified configurations
on smaller ground sets; it requires no direct positive certificate on
nine points.

\subsection{A lexicographic counterexample}
\label{finite-lex-section}
Pulaj and Wood\,\cite[Conjecture~1]{PulajWood2025} conjectured that, for
$n>k\geq3$, an FC lexicographic initial segment of $m$ $k$-sets with full
support $[n]$ implies $\FC(k,n)\leq m$.
Order four-subsets by lexicographic order on their increasing tuples,
using $1<2<\cdots<9$. The first fourteen are
\begin{equation}\label{finite-lex14}
\begin{split}
\mathcal E=\{&1234,1235,1236,1237,1238,1239,\\
&1245,1246,1247,1248,1249,1256,1257,1258\}.
\end{split}
\end{equation}
Thus this is ordinary lexicographic order, not colexicographic order or
numerical order of subset masks.

\begin{corollary}\label{finite-lex-counterexample}
There are two fourteen-block families of four-subsets with support $[9]$,
one FC and one Non-FC; the FC family is the lexicographic initial segment
\eqref{finite-lex14}.
\end{corollary}
\begin{proof}
Exactly two members of $\mathcal E$ contain~9.  Its other twelve members
form a family on $[8]$, which is FC by the published value
$\FC(4,8)=12$ \cite[Theorem~2.3]{PulajWood2025}; hence $\mathcal E$ is FC.
On the other hand,
\[
\mathcal H=\mathcal L\setminus\{6789\}
\]
has fourteen blocks and still has support $[9]$.  The extension
\eqref{finite-tagged-extension} contains $\mathcal H$ and makes every
point of $[9]$ scarce, so $\mathcal H$ is Non-FC.  Equivalently, the same
nine admissible families and negative combination
\eqref{finite-dual} remain a certificate after deleting a generator.
\end{proof}

This proof uses the published eight-point threshold and the explicit
negative witness, independently of the new exhaustive classification.
It disproves the conjecture: its full-support hypothesis holds, yet the
FC initial segment has fewer blocks than the universal threshold.
All fourteen members of $\mathcal E$ contain the pair $\{1,2\}$.
Proposition~\ref{con-common-pair} shows that fourteen is precisely the
threshold for this common-pair subclass, which explains why the
lexicographic example does not detect the unrestricted threshold.

The FC status of $\mathcal E$ also has a short standalone certificate, independent
of the full eight-point classification: a twelve-block subfamily of
$\mathcal E$ has a positive tree with $3015$ nodes and $1508$ leaves,
using the weights
$(6,6,4,4,4,3,3,3,0)$ on $[9]$.  This certificate and the explicit
negative auxiliaries for $\mathcal H$ are included with the lexicographic
witness data.  Thus the failure of lexicographic extremality can be checked
without the full sixteen-block enumeration.

\subsection{Reproducibility of the finite proof}
\label{finite-reproducibility}
The accompanying code repository contains $4333$ indexed records:
$3954$ positive and $379$ negative.  Its foundation contributes $2517$
records, and the later layers contribute $1816$, including the
fifteen-block obstruction.  The positive trees contain $26456004$ nodes
in total.

The lower-bound witness and lexicographic refutation can be checked on
their own. Establishing the upper bound requires the full certificate,
generation and coverage chain: verification of the negative families and
positive trees, regeneration of the orbit layers and hereditary filters,
positive-pattern coverage, and all three final enumerations.
The complete replay gives the counts above. Appendix~\ref{app:reproducibility}
identifies the code, data and replay instructions.

The computational proof relies on the supplied source, compiler, standard
libraries and hardware execution. It has not been formalized in a proof
assistant.
For an earlier Isabelle/HOL formalization of FC-family proofs and their
combinatorial searches, see Mari\'c, \v{Z}ivkovi\'c and
Vu\v{c}kovi\'c\,\cite{MaricZivkovicVuckovic2012}.

\section{Remaining questions}
\label{sec:questions}

For each fixed $k\ge5$, does $\FC(k,n)/n^{k-2}$ converge as
$n\to\infty$, and what is its limit? For $k=4$ our bounds place any
such limit between $1/4$ and $18$. Since the first version of this paper,
Faviel~\cite{Faviel} has reported $\FC(4,n)=n^2/4+O(n)$.
Describing Non-FC configurations with asymptotically
maximum size would be a natural step toward sharp constants and a
stability theorem.

Which $2$-reducible $k$-trees with cross-cut number one admit robust
certificates, and how few vertices can such a configuration have?
Theorem~\ref{thm:lifting} gives examples for every $k\ge4$, but its
finite-defect estimate produces iterated exponential growth. Smaller
configurations and sharper defect estimates, combined with quantitative
extremal bounds for these trees, could give useful explicit constants
and bounds when $k$ grows with $n$.

Can compatibility between the exact traces of a union-closed family
strengthen the boundary-and-defect inequalities enough to force an
abundant point? This asks for an extension of the method toward Frankl's
conjecture. Forcing an FC subconfiguration alone cannot suffice: when
$|U|\ge3$, the family $\{U\}$ has no FC subconfiguration by
Proposition~\ref{con-sunflower-obstruction}, although every point of $U$
is abundant. A useful inequality would have to combine information from
the actual trace families, including their union relations.

\section*{AI statement}
The author and AI models both made substantial mathematical contributions
to this manuscript. The author proposed extending the finite $\FC(4,9)$
work to the four-set case of Morris's conjecture and contributed to proof
development and refinement. The finite classification establishing
$\FC(4,9)=16$ was developed primarily by the models. The collaboration
developed the four-uniform pair-fibre and sunflower arguments. For the
asymptotic conjecture of Morris in arbitrary fixed uniformity, the collaboration refined and checked the
positive boundary margin, the robust pair-lifting estimates, the recursive
configurations in both parities, and their extremal embedding. GPT-6 Astra
(OpenAI) and Fable 5.1 (Anthropic) contributed to proof exploration,
computation, literature research, and preparation and review of the
manuscript, code and figures. The author takes full
responsibility for all mathematical results and the contents of this manuscript.

\appendix
\section{Elementary four-uniform estimates}
\label{app:elementary}

A $k$-petal sunflower with core $D$ is a collection of $k$ distinct sets
whose pairwise intersections are all exactly $D$. In this appendix, $k$ denotes the number of petals,
not the uniformity. All hypergraphs are simple.

A related heavy-pair decomposition and the same vertex-link reduction appear
in Buci\'c, Dragani\'c, Sudakov and
Tran\,\cite[Lemmas~2.3, 3.1 and~3.4]{BDST2021}; we give an explicit estimate
below. The earlier fixed-petal bounds and link argument are in
Duke and Erd\H{o}s\,\cite[Sections~3--4]{DukeErdos1977}. Our application
uses the FC sunflower criterion of Theorem~\ref{thm:sunflower}.

\begin{lemma}\label{lem:graph-bound}
A graph of maximum degree at most $d$ and matching number at most $q$ has
at most $2qd$ edges.
\end{lemma}
\begin{proof}
The endpoints of a maximal matching form a vertex cover. There are at most
$2q$ endpoints, and their degree sum bounds the number of edges by $2qd$.
\end{proof}

\begin{lemma}\label{lem:triple-bound}
Let $k\geq2$. A three-uniform hypergraph $\mathcal{T}$ on $N$ points with no
$k$-petal sunflower having a one-point core satisfies
\begin{equation}\label{eq:triple-bound}
 |\mathcal{T}|\leq\frac{10}{3}(k-1)^2N.
\end{equation}
\end{lemma}
\begin{proof}
Put $q=k-1$. Each vertex link $L_v$ has matching number at most $q$, since
a matching of size $k$ would give the forbidden sunflower. Call a pair
\emph{heavy} if at least $2k-1=2q+1$ triples contain it, and let $G$ be the
graph of heavy pairs.

We claim that $\Delta(G)\leq q$. Otherwise a vertex $x$ has distinct heavy
neighbours $y_1,\ldots,y_k$. Choose successively a third point $z_i$ from
the link of the heavy pair $\{x,y_i\}$, so $z_i\ne x,y_i$ and
$\{x,y_i,z_i\}\in\mathcal T$, avoiding every other $y_j$ and every
previously chosen $z_j$. Of at least $2k-1$ possible third points, at most
$(k-1)+(i-1)\leq2k-2$ are forbidden. Thus the choices exist and the triples
form a sunflower with core $\{x\}$, a contradiction.

Let $\mathcal{T}_0$ consist of the triples containing no heavy pair. Every
vertex link within $\mathcal{T}_0$ has maximum degree at most $2q$ and
matching number at most $q$. Lemma~\ref{lem:graph-bound} bounds each such
link by $4q^2$ edges. Summing the $N$ link sizes counts each triple three
times, so $|\mathcal{T}_0|\leq(4/3)q^2N$.

For each remaining triple choose one heavy pair by a fixed rule, and assign
the triple to its third vertex $v$. The pairs assigned to a fixed $v$ form
a graph contained both in $G$ and in $L_v$. Its maximum degree is at most
$q$ and its matching number at most $q$; hence it has at most $2q^2$ edges.
Distinct triples assigned to $v$ give distinct pairs. Thus there are at
most $2q^2N$ remaining triples, proving \eqref{eq:triple-bound}.
\end{proof}

\begin{proposition}\label{prop:four-bound}
Let $k\ge2$. A four-uniform hypergraph $\mathcal{H}$ on $n$ points with no $k$-petal
sunflower having a two-point core satisfies
\begin{equation}\label{eq:four-bound}
 |\mathcal{H}|\leq\frac56(k-1)^2n(n-1).
\end{equation}
\end{proposition}
\begin{proof}
Every vertex link is a three-uniform hypergraph on at most $n-1$ points
with no one-core $k$-petal sunflower: adjoining the removed vertex would
give a forbidden two-core sunflower. Apply Lemma~\ref{lem:triple-bound}
to each link, sum over the $n$ vertices, and divide by four.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:quadratic}]
A Non-FC four-uniform configuration contains no copy of $\mathcal{S}_9$,
by Theorem~\ref{thm:sunflower} and monotonicity. Substituting $k=9$ in
\eqref{eq:four-bound} bounds its size by $(160/3)n(n-1)$. For $n\geq20$,
the complete four-uniform hypergraph contains $\mathcal{S}_9$, so an FC
threshold exists. If the displayed numerical bound exceeds the total
number of possible blocks, existence gives the same claimed inequality;
otherwise every larger block count is FC. This proves the upper bound in
Theorem~\ref{thm:quadratic}.

Corollary~\ref{cor:morris-quarter} proves the lower bound in
\eqref{eq:main-bounds} and its leading coefficient $1/4$ in
\eqref{eq:sharp-four-summary}. The asymptotic upper bound is
Corollary~\ref{cor:asymptotic-refinement}.
\end{proof}

The explicit upper estimate in Theorem~\ref{thm:quadratic} exceeds $\binom n4$
for $20\le n\le38$. For $20\le n\le106$, the restriction bound
\eqref{con-direct-bound} is smaller; the recurrence in
Appendix~\ref{sec:consequences} sharpens the small-order estimates further.

\section{Lower bounds for Frankl-complete thresholds}
\label{app:lower}

We first give an elementary negative certificate and use union closure to
obtain lower bounds in every fixed uniformity.

\subsection{An elementary four-uniform construction}

Let $T_1,\ldots,T_r$ be disjoint triples and $D$ a disjoint $p$-element set,
where $r\geq1$ and $p\geq3r$. On their union $U$, define
\begin{equation}\label{eq:lower-construction}
 \mathcal{H}_{r,p}=\{T_i\cup\{y\}:1\leq i\leq r,\ y\in D\}.
\end{equation}
It has $rp$ blocks and $3r+p$ points. For each $z\in U$ use
$\mathcal{E}_z$ from \eqref{eq:coatom-template}, with generators
$\mathcal{H}_{r,p}$. These families are admissible by the argument following
that equation. Put $A=2^{3r-3}$ and $B=2^{p-1}$.

For $z\in T_i$, direct counting gives
\begin{equation}\label{eq:lower-triple-row}
 \rho_u(\mathcal{E}_z)=
 \begin{cases}
 -A(3\cdot2^p+1),&u=z,\\
 A(2^p-1),&u\in T_i\setminus\{z\},\\
 0,&u\in T_j,\ j\ne i,\\
 A,&u\in D.
 \end{cases}
\end{equation}
Indeed, the upward part requires all of $T_i$ and a nonempty subset of $D$;
the other $3r-3$ triple coordinates are free. Its size is $A(2^p-1)$, while
the lower cube has size $4A2^p$. Their difference gives the first row entry.
For a fixed $D$-coordinate, the nonempty subsets of $D$ have total imbalance
$1$, giving the last entry.

For $z\in D$, the corresponding row is
\begin{equation}\label{eq:lower-D-row}
 \rho_u(\mathcal{E}_z)=
 \begin{cases}
 -B7^r,&u=z,\\
 0,&u\in D\setminus\{z\},\\
 B7^{r-1},&u\in\bigcup_iT_i.
 \end{cases}
\end{equation}
Here the upward part contains $z$ and at least one full triple. Of the $8^r$
subsets of the triple coordinates, exactly $7^r$ contain no full triple.
For a specified coordinate their total imbalance on that omitted family is
$-7^{r-1}$, because the seven proper subsets of one triple have imbalance
$-1$ at each of its coordinates.

Put $\Gamma=AB7^{r-1}>0$. Assign multiplier $B7^r=7\Gamma/A$ to every
triple-coordinate row and $(p+1)A$ to every $D$-coordinate row.
The summed imbalances at individual coordinates are
\begin{equation}\label{eq:lower-total}
 \sum_z\lambda_z\rho_u(\mathcal{E}_z)=
 \begin{cases}
 \Gamma\bigl(p(p+1)-7(2^p+3)\bigr),&u\in\bigcup_iT_i,\\
 7\Gamma(3r-p-1),&u\in D.
 \end{cases}
\end{equation}
The second quantity is negative because $p\geq3r$. For the first, the
inequality $p(p+1)\leq2^{p+1}$ holds for $p\geq1$: check $p=1,2$, and
then use $(p+2)/p\leq2$ for the induction step. Thus
$p(p+1)<7(2^p+3)$ as well. All multipliers are nonnegative integers, so
Lemma~\ref{lem:negative-certificate} proves that
$\mathcal{H}_{r,p}$ is Non-FC.

The tagged construction in that lemma is fully explicit here. The
empty-tag family has
\[
 |\cl{\mathcal{H}_{r,p}\cup\{\varnothing\}}|
 =1+(2^r-1)(2^p-1)
\]
members: each nonempty generated set consists of a nonempty union of whole
triples and a nonempty subset of $D$.

\subsection{Lower bounds in every uniformity}

\begin{proposition}\label{prop:elementary-inherited}
Let $k\ge4$, $r\ge1$ and $p\ge\max\{3r,k-3\}$. With the triples and
set $D$ above, the configuration
\[
 \mathcal H^{(k)}_{r,p}
 =\{T_i\cup S:1\le i\le r,\ S\in\tbinom D{k-3}\}
\]
is Non-FC. It has $r\binom p{k-3}$ generators and support of size $3r+p$.
\end{proposition}
\begin{proof}
For each nonempty $S\subseteq D$,
\[
 T_i\cup S=\bigcup_{y\in S}(T_i\cup\{y\}).
\]
Thus $\mathcal H^{(k)}_{r,p}$ is contained in the union closure of the
Non-FC configuration $\mathcal H_{r,p}$, and
Lemma~\ref{lem:nonfc-closure} applies. Different triples give different
generators, and for a fixed triple different choices of $S$ give different
intersections with $D$. This proves the count. Since $1\le k-3\le p$,
every point of every triple and of $D$ belongs to some generator.
\end{proof}

\begin{corollary}\label{cor:elementary-all-k}
For every fixed $k\ge2$, there is $c_k>0$ such that
$\FC(k,n)\ge c_kn^{k-2}$ for all sufficiently large $n$.
For fixed $k\ge4$, more explicitly,
\begin{equation}\label{eq:elementary-all-k}
 \FC(k,n)\ge
 \left(\frac1{6\,2^{k-3}(k-3)!}+o(1)\right)n^{k-2}.
\end{equation}
\end{corollary}
\begin{proof}
We use Morris's existence theorem \cite[Theorem~11]{Morris2006} whenever
$n\ge2k-2$. For $k\ge4$, put $r=\lfloor n/6\rfloor$ and $p=n-3r$. Then $p\ge3r$,
and for sufficiently large $n$ we also have $r\ge1$ and $p\ge k-3$.
Proposition~\ref{prop:elementary-inherited} gives
\[
 \FC(k,n)\ge r\binom p{k-3}+1.
\]
Since $r=n/6+O(1)$ and $p=n/2+O(1)$, this proves
\eqref{eq:elementary-all-k}. In particular, for $k=4$ and $n\ge6$ this gives
\[
 \FC(4,n)\ge r(n-3r)+1,\qquad r=\lfloor n/6\rfloor.
\]
Writing $r=n/6-\varepsilon$, $0\le\varepsilon<1$, gives
$r(n-3r)=n^2/12-3\varepsilon^2$.

For $k=3$, take $r$ disjoint triples on a support of size $3r$.
For a point $z$ in one triple, the family in \eqref{eq:coatom-template}
consists of the full cube avoiding $z$ and all sets containing that
triple. With $A=2^{3r-3}$, its imbalance row has entry $-3A$ at $z$,
entry $A$ at each of the other two points of its triple, and zero elsewhere.
Summing these rows with equal multipliers gives $-A$ in every coordinate.
Lemma~\ref{lem:negative-certificate} therefore proves that the disjoint
triples are Non-FC. Taking $r=\lfloor n/3\rfloor$ gives
$\FC(3,n)\ge\lfloor n/3\rfloor+1$ for $n\ge4$; unused ambient points
are permitted. For $k=2$, the pair seed in Lemma~\ref{lem:seeds} gives
$\FC(2,n)=1$ for $n\ge2$.
\end{proof}

For $k\ge4$, Corollary~\ref{cor:morris-all-k} strengthens the coefficient
in~\eqref{eq:elementary-all-k}; the elementary construction above already
gives the order required for Theorem~\ref{thm:main}.

\subsection{Morris's ordered four-block construction}

Let $n=4r+p$, where $r\ge1$ and $p\ge7$ are integers. Order $[n]$ as consecutive
blocks $Q_i=\{a_i,b_i,c_i,d_i\}$, $0\le i<r$, followed by a tail $D$
of size $p$, with $a_i<b_i<c_i<d_i$. Let $L_i$ be the set of points
after $Q_i$. Morris's construction $B(n,4,r)$ \cite[Theorem~12, proof sketch]{Morris2006}
is
\begin{equation}\label{eq:morris-construction}
 \mathcal M_{r,p}
 =\bigcup_{i=0}^{r-1}\left(\{Q_i\}\cup
 \{\{a_i,b_i,c_i,y\},\{a_i,b_i,d_i,y\}:y\in L_i\}\right).
\end{equation}
We call $a_i,b_i$ the central points and $c_i,d_i$ the outer points
of $Q_i$. Its support is $[n]$: the blocks $Q_i$ cover the first $4r$
points, and every $y\in D$ lies in $\{a_0,b_0,c_0,y\}$.

\begin{proposition}\label{prop:morris-certificate}
For every $r\ge1$ and $p\ge7$, the configuration $\mathcal M_{r,p}$
is Non-FC.
\end{proposition}
\begin{proof}
We calculate the rows from the product structure of the omitted families
over the blocks, then choose geometric multipliers so that each block's
negative contribution dominates the contributions from later blocks.
For each $z\in[n]$, use the admissible family
\[
 \mathcal E_z=2^{[n]\setminus\{z\}}
 \cup\up\{G\in\mathcal M_{r,p}:z\in G\},
\]
where the upward closure is taken in $2^{[n]}$. Admissibility follows
from \eqref{eq:coatom-template}. Write
$\rho_u(\mathcal E)=2|\{A\in\mathcal E:u\in A\}|-|\mathcal E|$.
We first compute its rows by counting the omitted family
$\mathcal N_z=2^{[n]}\setminus\mathcal E_z$. Since the full cube has
zero imbalance, $\rho_u(\mathcal E_z)=-\rho_u(\mathcal N_z)$.

Every set in $\mathcal N_z$ contains $z$. If $z\in Q_i$, its intersection
with each earlier block must avoid both designated triples $abc$ and $abd$.
These conditions are independent across the earlier blocks; generators
from later blocks cannot contain $z$.
There are $13$ such subsets of a four-point block; their imbalances are
$-3$ at each central point and $-1$ at each outer point. Put
\[
 s_i=2^{|L_i|}=2^{p+4(r-1-i)},\qquad
 \gamma_u=\begin{cases}3,&u\text{ central},\\1,&u\text{ outer}.
 \end{cases}
\]
After these earlier blocks are removed, the remaining omitted subsets
have the counts and imbalances in~\eqref{eq:morris-omitted-counts}.
Here $z'$ is the other point of the
same type as $z$, and the indicated central or outer coordinate is different
from $z$.
\begin{equation}\label{eq:morris-omitted-counts}
\begin{array}{c|cc}
 &z\text{ central}&z\text{ outer}\\ \hline
 \text{number of omitted subsets}&5s_i+2&6s_i+1\\
 \text{imbalance at }z'&-3s_i+2&-1\\
 \text{imbalance at each opposite-type point}&-s_i&-2s_i+1\\
 \text{imbalance at each point of }L_i&-2&-1
\end{array}
\end{equation}
Indeed, if the later subset is nonempty, a fixed central $z$ permits
five local subsets and a fixed outer $z$ permits six; if it is empty,
either permits seven. For example, with $z=a_i$ and a nonempty later
subset, either $b_i$ is absent or $b_i$ is present and $c_i,d_i$ are
absent. With $z=c_i$, a nonempty later subset requires that $a_i,b_i$
are not both present, while $d_i$ is free. With an empty later subset,
only the full local block is excluded. These descriptions also give all
the displayed imbalances.

Consequently, the complete row formulas, divided by $13^i$, are
\begin{equation}\label{eq:morris-central-row}
 \frac{\rho_u(\mathcal E_z)}{13^i}=
 \begin{cases}
 -(5s_i+2),&u=z,\\
 3s_i-2,&u\text{ the other central point of }Q_i,\\
 s_i,&u\text{ an outer point of }Q_i,\\
 \gamma_u(5s_i+2)/13,&u\in Q_j,\ j<i,\\
 2,&u\in L_i,
 \end{cases}
 \qquad(z\text{ central in }Q_i),
\end{equation}
\begin{equation}\label{eq:morris-outer-row}
 \frac{\rho_u(\mathcal E_z)}{13^i}=
 \begin{cases}
 -(6s_i+1),&u=z,\\
 2s_i-1,&u\text{ a central point of }Q_i,\\
 1,&u\text{ the other outer point of }Q_i,\\
 \gamma_u(6s_i+1)/13,&u\in Q_j,\ j<i,\\
 1,&u\in L_i,
 \end{cases}
 \qquad(z\text{ outer in }Q_i).
\end{equation}
For $z\in D$, every block avoids the two triples, while the other tail
coordinates are free. Thus, with $K=2^{p-1}13^r$,
\begin{equation}\label{eq:morris-tail-row}
 \frac{\rho_u(\mathcal E_z)}K=
 \begin{cases}
 -1,&u=z,\\
 3/13,&u\text{ central},\\
 1/13,&u\text{ outer},\\
 0,&u\in D\setminus\{z\}.
 \end{cases}
\end{equation}

For this certificate assign the positive rational row multipliers
\begin{equation}\label{eq:morris-multipliers}
 \begin{aligned}
 \lambda_{a_i}=\lambda_{b_i}
   &=\frac{11}{4}(p+13)(13/2)^{r-1-i},\\
 \lambda_{c_i}=\lambda_{d_i}
   &=(p+13)(13/2)^{r-1-i},\\
 \lambda_z&=1\qquad(z\in D).
 \end{aligned}
\end{equation}
Define
\[
 v_i=\frac{p+13}{13}\,8^{r-1-i},\qquad
 \eta_i=\frac{26v_i}{s_i},\qquad
 \sigma_i=\sum_{j<i}\eta_j\quad(0\le i\le r),
\]
and
\[
 W_i=\frac p{13}+
 \sum_{j>i}\left(\frac{79}{13}+\frac2{s_j}\right)v_j
 \qquad(0\le i<r).
\]
The normalization is
$\lambda_{c_i}13^is_i/K=2v_i$, with the central multiplier $11/4$
times as large. Substitution in
\eqref{eq:morris-central-row}--\eqref{eq:morris-tail-row} therefore gives
\begin{equation}\label{eq:morris-totals}
 \frac1K\sum_z\lambda_z\rho_u(\mathcal E_z)=
 \begin{cases}
 -3v_i-\eta_i+\sigma_i+3W_i,&u\in\{a_i,b_i\},\\
 -v_i+\sigma_i+W_i,&u\in\{c_i,d_i\},\\
 \sigma_r-1,&u\in D.
 \end{cases}
\end{equation}
At a central or outer point of $Q_i$, the contribution from its own block
is $-3v_i-\eta_i$ or $-v_i$, respectively; the tail contributes
$3p/13$ or $p/13$. An earlier block contributes $\eta_j$ to each later coordinate;
a later block contributes
$\gamma_u(79/13+2/s_j)v_j$ to a coordinate $u$ of $Q_i$.

Since $s_j\ge2^p$ and $p\ge7$, we have $79/13+2/s_j<7$.
The relation $v_j=v_i8^{i-j}$ gives, including when the sum is empty,
\[
 W_i\le\frac p{13}+7\sum_{j>i}v_j
 =\frac p{13}+v_i-v_{r-1}=v_i-1.
\]
Equality holds precisely when $i=r-1$. Also
\[
 \sigma_r=\frac{4(p+13)}{2^p}(1-2^{-r})
 <\frac{4(p+13)}{2^p}\le\frac58.
\]
The last bound holds at $p=7$ and decreases thereafter, since the ratio
of successive values is $(p+14)/(2(p+13))<1$. In particular, the
central, outer and tail expressions in \eqref{eq:morris-totals} are
at most $\sigma_i-3-\eta_i$, $\sigma_i-1$ and $\sigma_r-1$, respectively, and are
all strictly negative. Multiplying every multiplier in
\eqref{eq:morris-multipliers} by $4\cdot2^{r-1}$ makes them positive
integers and preserves these signs. Lemma~\ref{lem:negative-certificate}
proves that $\mathcal M_{r,p}$ is Non-FC.
\end{proof}

\begin{corollary}\label{cor:morris-quarter}
For $n\ge11$, put $q=\lfloor(n-7)/4\rfloor$. Then
\[
 \FC(4,n)\ge1+q(2n-4q-3)=\frac14n^2-O(n).
\]
\end{corollary}
\begin{proof}
The generators in \eqref{eq:morris-construction} are distinct, and their
number is
\[
 \sum_{i=0}^{r-1}(1+2(n-4i-4))=r(2n-4r-3).
\]
Take $r=q\ge1$ and $p=n-4q\in\{7,8,9,10\}$ in
Proposition~\ref{prop:morris-certificate}. The threshold exists in this
range by \cite[Theorem~11]{Morris2006}. More precisely,
\[
 1+q(2n-4q-3)=\frac{n^2}{4}-\frac{3n}{4}
              +1+\frac{3p-p^2}{4},
\]
so the error after the quadratic and linear terms is bounded.
\end{proof}

\subsection{Higher uniformities by union closure}

\begin{corollary}\label{cor:morris-all-k}
Let $k\ge4$ and $n\ge\max\{11,2k-2\}$, and put
$q=\lfloor(n-7)/4\rfloor$. Then
\begin{equation}\label{eq:morris-all-k-exact}
 \FC(k,n)\ge1+\sum_{i=0}^{q-1}
 \left[\binom{n-4i-3}{k-3}+\binom{n-4i-4}{k-3}\right],
\end{equation}
where $\binom md=0$ for $0\le m<d$. Consequently, for every fixed
integer $k\ge4$, as $n\to\infty$,
\begin{equation}\label{eq:morris-all-k-asymptotic}
 \FC(k,n)\ge\frac{n^{k-2}}{2(k-2)!}-O_k(n^{k-3}).
\end{equation}
\end{corollary}
\begin{proof}
Under the hypotheses, use the same ordered blocks and let
$B(n,k,q)$ consist of $T\cup S$, where $T$ is either
$\{a_i,b_i,c_i\}$ or $\{a_i,b_i,d_i\}$ for some $i<q$, and $S$ is
any $(k-3)$-subset of the points strictly after $\max T$.
This is Morris's construction \cite[Theorem~12, proof sketch]{Morris2006}.
Every such generator satisfies
\[
 T\cup S=\bigcup_{x\in S}(T\cup\{x\}),
\]
and each four-set on the right belongs to $\mathcal M_{q,n-4q}$;
for $T=\{a_i,b_i,c_i\}$ the choice $x=d_i$ gives $Q_i$.
Thus $B(n,k,q)\subseteq\cl{\mathcal M_{q,n-4q}}$ and is Non-FC by
Lemma~\ref{lem:nonfc-closure}. Its first three points uniquely determine
$T$, so its generators are distinct and their number is the sum in
\eqref{eq:morris-all-k-exact}. To conclude the threshold inequality we
use $n\ge2k-2$, which ensures existence by
\cite[Theorem~11]{Morris2006}.

For the asymptotic estimate fix $k\ge4$, write $d=k-3$ and
$p=n-4q\in\{7,8,9,10\}$, and reverse the summation. Its terms become
\[
 \binom{p+4j-3}{d}+\binom{p+4j-4}{d},\qquad 1\le j\le q.
\]
For either offset, the binomial polynomial equals
$4^dj^d/d!+O_k(j^{d-1}+1)$, uniformly in these four values of $p$.
Therefore the sum is
\[
 \frac{2\cdot4^d}{d!(d+1)}q^{d+1}+O_k(q^d)
 =\frac{n^{d+1}}{2(d+1)!}+O_k(n^d),
\]
which proves \eqref{eq:morris-all-k-asymptotic}.
\end{proof}

\clearpage
\section{Classification tables}
\label{app:catalogues}
The tables below give the generation counts used in Section~\ref{sec:finite}.

\begin{table}[htbp]
\centering
\caption{Seven-point cases requiring direct certificates after hereditary
pruning.  These are not the counts of all four-uniform configurations.}
\label{finite-table-seven}
\begin{tabular}{rrrr}
\toprule
Blocks & Candidates & FC & Non-FC\\
\midrule
1 & 1 & 0 & 1\\
2 & 3 & 0 & 3\\
3 & 10 & 0 & 10\\
4 & 38 & 0 & 38\\
5 & 137 & 11 & 126\\
6 & 391 & 280 & 111\\
7 & 68 & 52 & 16\\
8 & 3 & 0 & 3\\
9 & 1 & 0 & 1\\
10 & 1 & 1 & 0\\
\midrule
Total & 653 & 344 & 309\\
\bottomrule
\end{tabular}

\end{table}

\begin{table}[htbp]
\centering
\caption{Eight-point generation and the retained over-approximations
$\mathcal R_m$. Raw candidate orbits are generation output; neither column
is a classification of all eight-point configurations.}
\label{finite-table-eight}
\begin{tabular}{rrr}
\toprule
Blocks $m$ & Raw candidate orbits & $|\mathcal R_m|$\\
\midrule
5 & 610 & 600\\
6 & 4085 & 3474\\
7 & 21444 & 11119\\
8 & 63608 & 12378\\
9 & 71548 & 4837\\
10 & 20507 & 825\\
\bottomrule
\end{tabular}

\end{table}

\FloatBarrier
\section{Additional finite bounds and common-pair configurations}
\label{con-section}
\label{sec:consequences}

The exact nine-point threshold gives useful bounds on larger ground sets by
restriction counting. A separate classification within the common-pair
subclass illustrates a limitation of arguments that look only for FC
configurations on smaller supports.

\subsection{Restriction counting and small ground sets}

Write $B_k(n)=\FC(k,n)-1$ whenever the threshold is finite.  Thus $B_k(n)$
is the maximum number of blocks in a Non-FC $k$-uniform configuration on a
fixed $n$-point ambient set; unused points are allowed.  For $X\subseteq[n]$,
write
\[
 \mathcal H[X]=\{A\in\mathcal H:A\subseteq X\}.
\]
This is a restriction of the block family, not the family of traces
$\{A\cap X:A\in\mathcal H\}$.

\begin{proposition}\label{con-restriction}
Suppose $n\ge r\ge k$ and $\FC(k,r)$ is finite.  Then
\begin{equation}\label{con-counting}
 B_k(n)\le
 \left\lfloor\frac{B_k(r)}{\binom rk}\binom nk\right\rfloor.
\end{equation}
In particular, whenever the preceding threshold is finite and $n>k$,
\begin{equation}\label{con-recurrence}
 B_k(n)\le
 \left\lfloor\frac{n}{n-k}B_k(n-1)\right\rfloor.
\end{equation}
\end{proposition}

\begin{proof}
Let $\mathcal H\subseteq\binom{[n]}k$ be Non-FC.  Every subconfiguration
is Non-FC, since a configuration containing an FC subconfiguration is itself
FC.  Hence $|\mathcal H[X]|\le B_k(r)$ for every $r$-set $X$.
Counting pairs $(A,X)$ with $A\in\mathcal H$, $|X|=r$, and $A\subseteq X$
gives
\[
 |\mathcal H|\binom{n-k}{r-k}
 =\sum_{X\in\binom{[n]}r}|\mathcal H[X]|
 \le B_k(r)\binom nr.
\]
Division and integrality give \eqref{con-counting}.  The same argument
also shows that sufficiently large configurations are FC, so the threshold
on $n$ points is finite.  Setting $r=n-1$ gives
\eqref{con-recurrence}.
\end{proof}

This is the local-to-global counting argument for FC thresholds
used by Pulaj and Wood~\cite[Theorem~2.7]{PulajWood2025};
we use the floor form coming directly from the integer extremal count.
The equality $\FC(4,9)=16$ therefore implies
\begin{equation}\label{con-direct-bound}
 \FC(4,n)\le 1+\left\lfloor\frac5{42}\binom n4\right\rfloor
 \qquad(n\ge9).
\end{equation}
Successive application of \eqref{con-recurrence} retains the gains from
rounding at intermediate values: put $b_9=15$ and
$b_n=\lfloor nb_{n-1}/(n-4)\rfloor$ for $n\ge10$.
Then $\FC(4,n)\le b_n+1$. These estimates give useful bounds for small $n$.

\begin{table}[htbp]
\centering
\caption{Certified lower bounds and upper bounds obtained from
$\FC(4,9)=16$ by the restriction recurrence \eqref{con-recurrence}.
At $n=9$, the lower and upper bounds coincide.}
\label{con-bounds-table}
\begin{tabular}{lrrrrrrrr}
\toprule
$n$ & 9 & 10 & 11 & 12 & 13 & 14 & 15 & 16\\
\midrule
Lower bound for $\FC(4,n)$ & 16 & 20 & 25 & 28 & 34 & 40 & 46 & 52\\
Upper bound for $\FC(4,n)$ & 16 & 26 & 40 & 59 & 84 & 117 & 159 & 211\\
\bottomrule
\end{tabular}

\end{table}

The lower bounds in Table~\ref{con-bounds-table} have a different origin.
The companion repository described in Appendix~\ref{app:reproducibility}
contains the certificates and replay instructions.
The electronic certificates give Non-FC configurations with $19$ blocks on
ten points and $24$ blocks on eleven points.  Their respective negative
integer combinations of admissible-family imbalance rows are
\[
\begin{split}
 &(-910,-910,-986,-986,-910,-1066,-1014,-884,-1066,-1066),\\
 &(-1245,-1245,-671,-671,-1261,-1261,-689,-689,-689,-1079,-1079).
\end{split}
\]
Each coordinate is strictly negative, so
Lemma~\ref{lem:negative-certificate} applies.  The full block lists, auxiliary
families and nonnegative multipliers are supplied with the certificates.

The entries for $12\le n\le16$ use the existing Morris construction~\cite[Theorem~12(b)]{Morris2006},
with finite negative certificates supplied here.  In one-based notation,
for $0\le i<r$ take all blocks
\[
 \{4i+1,4i+2,4i+3,x\}\quad(4i+4\le x\le n),
 \qquad
 \{4i+1,4i+2,4i+4,x\}\quad(4i+5\le x\le n).
\]
Write $B(n,4,r)$ for this block family, using Morris's notation. The choice $(n,r)=(16,3)$
gives $51$ blocks. For each $j\in[16]$, the subsets avoiding $j$ together
with the supersets of blocks containing $j$ form an admissible family.
The supplied nonnegative integer multipliers combine their imbalance
rows into a vector strictly negative in every coordinate. Thus
$B(16,4,3)$ is Non-FC by Lemma~\ref{lem:negative-certificate}.
This is the ordered-block construction in \eqref{eq:morris-construction}
with a four-point tail. Its certificate is supplied separately, since
Proposition~\ref{prop:morris-certificate} requires at least seven tail points.

For $12\le n\le16$, restricting $B(16,4,3)$ to $[n]$ gives exactly
$B(n,4,3)$, which has $6n-45$ blocks. Every subconfiguration of a
Non-FC configuration is Non-FC, including when its support is smaller.
Consequently,
\begin{equation}\label{con-morris-small}
 \FC(4,n)\ge6n-44\qquad(12\le n\le16).
\end{equation}
We do not claim that~\eqref{con-morris-small} or the recurrence is optimal.
For comparison, Pulaj and Wood\,\cite[Theorem~2.6]{PulajWood2025}
previously established $\FC(4,10)\geq16$; the ten-point certificate here
improves this lower bound to $20$. Thus their Table~1 entry $16$ cannot be
exact, as it would be under their Conjecture~1.

\subsection{Common pairs and proper-support obstructions}

For positive integers $a_1,\ldots,a_m$, define
$T(a_1,\ldots,a_m)$ as follows.  Take a fixed pair $C$ and disjoint sets
$V_1,\ldots,V_m$, disjoint from $C$, with $|V_i|=a_i$.  The blocks are
$C\cup\{u,v\}$, where $u$ and $v$ belong to different parts.

\begin{proposition}[Computer-assisted]\label{con-common-pair}
Every family of fourteen distinct four-subsets of a fixed nine-point set
which contain a common pair is FC.  There is a Non-FC family of thirteen
such blocks.  Moreover, $T(3,3,1)$ is FC but contains no FC subconfiguration
supported on at most eight points.
\end{proposition}

\begin{proof}
Deleting the common pair identifies a fourteen-block configuration with a
fourteen-edge graph on seven residual vertices.  Its complement has seven
edges.  The supplied coverage verifier generates all
$\binom{21}{7}=116280$ labeled complements and partitions them into their
$65$ permutation orbits.  For $62$ orbits it verifies an embedding of an
eight-point FC configuration; the remaining three have direct nine-point
positive certificates.  Each embedding is checked on the actual four-set
masks.  The positive certificates are complete decision trees for
nonnegative weighted share over admissible families, verified by exact
integer flow bounds.  The manifest identifies every input, weight vector,
tree and embedding. Thus every possible complement is covered.

For sharpness, the file \texttt{lower13\_on9.json} lists thirteen
common-pair blocks and nine admissible families.  Their integer
multipliers are
\[
 (76399,76399,16423,16423,9650,3276,3276,26,26),
\]
and their combined imbalance row is $(-5408,\ldots,-5408)$.
The certificate verifier reconstructs each family, checks union closure
and generator stability, and recomputes the row identity.  The negative
certificate lemma proves that this configuration is Non-FC.

Finally, $T(3,3,1)$ has $3\cdot3+3+3=15$ blocks and is FC by the
fourteen-block assertion.  Deleting a core point leaves no block;
deleting the singleton part leaves $T(3,3)$; deleting a point from either
three-point part leaves a copy of $T(3,2,1)$.  The last two configurations
have nine and eleven blocks, respectively, and the supplied admissible-family
certificates have constant negative combined rows $(-72,\ldots,-72)$
and $(-32,\ldots,-32)$.  Thus every eight-point restriction is Non-FC.
Every subconfiguration on a smaller support lies in an eight-point
restriction, and is Non-FC by hereditary monotonicity.
\end{proof}

The common-pair hypothesis is essential: the unrestricted threshold on
nine points is sixteen.  The last assertion also explains why a search
based only on containing FC configurations on proper supports cannot
recognize every FC configuration.

\FloatBarrier
\section{Code and data}
\label{app:reproducibility}

The code and exact certificate data for Section~\ref{sec:finite} and
Appendix~\ref{sec:consequences} are available at
\url{https://github.com/michaeliu4/frankl-complete-four-sets}.
The finite computations in this manuscript, version \texttt{V2}, use the
unchanged data and checkers in the companion
\href{https://github.com/michaeliu4/frankl-complete-four-sets/releases/tag/V1}{release \texttt{V1}},
\href{https://github.com/michaeliu4/frankl-complete-four-sets/tree/17002022f9bb033fb6b40e7b5d1484e78ceb0ac2}{commit \texttt{17002022}}.
The repository README gives software requirements, replay commands and
expected outputs.

The bounds in~\eqref{con-morris-small} use the sixteen-point entry in
\path{finite_bounds/morris_exact.json}, followed by the restriction
argument in Appendix~\ref{sec:consequences}.

\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}
\providecommand{\MR}{\relax\ifhmode\unskip\space\fi MR }
\providecommand{\MRhref}[2]{%
  \href{http://www.ams.org/mathscinet-getitem?mr=#1}{#2}
}
\providecommand{\href}[2]{#2}


\begin{thebibliography}{10}

\bibitem{BBS2023}
Domagoj Brada\v{c}, Matija Buci\'{c}, and Benny Sudakov, \emph{Tur\'{a}n numbers of sunflowers}, Proceedings of the American Mathematical Society \textbf{151} (2023), no.~3, 961--975, \href{https://arxiv.org/abs/2110.11319v2}{arXiv:2110.11319v2}.

\bibitem{BDST2021}
Matija Buci\'{c}, Nemanja Dragani\'{c}, Benny Sudakov, and Tuan Tran, \emph{Unavoidable hypergraphs}, Journal of Combinatorial Theory, Series B \textbf{151} (2021), 307--338.

\bibitem{ChungFrankl1987}
Fan R.~K. Chung and Peter Frankl, \emph{The maximum number of edges in a 3-graph not containing a given star}, Graphs and Combinatorics \textbf{3} (1987), 111--126.

\bibitem{Dinic1970}
E.~A. Dinic, \emph{Algorithm for solution of a problem of maximum flow in a network with power estimation}, Soviet Mathematics Doklady \textbf{11} (1970), no.~5, 1277--1280.

\bibitem{DukeErdos1977}
Richard~A. Duke and Paul Erd\H{o}s, \emph{Systems of finite sets having a common intersection}, Proceedings of the Eighth Southeastern Conference on Combinatorics, Graph Theory and Computing, 1977, pp.~247--252.

\bibitem{Faviel}
Elijah Faviel, \href{https://github.com/efaviel/systems-theology-research/tree/main/papers/frankl-four-set-threshold}{\emph{The Frankl-complete threshold for four-sets}}, working paper 7, revision 2, December 13, 2026.

\bibitem{FranklFuredi1985}
Peter Frankl and Zolt\'{a}n F\"{u}redi, \emph{Forbidding just one intersection}, Journal of Combinatorial Theory, Series A \textbf{39} (1985), no.~2, 160--176.

\bibitem{FranklFuredi1987}
Peter Frankl and Zolt\'{a}n F\"{u}redi, \emph{Exact solution of some {Tur\'{a}n}-type problems}, Journal of Combinatorial Theory, Series A \textbf{45} (1987), no.~2, 226--262.

\bibitem{Furedi1983}
Zolt\'{a}n F\"{u}redi, \emph{On finite set-systems whose every intersection is a kernel of a star}, Discrete Mathematics \textbf{47} (1983), 129--132.

\bibitem{FurediJiang2015}
Zolt{\'a}n F{\"u}redi and Tao Jiang, \emph{Tur{\'a}n numbers of hypergraph trees}, 2015, arXiv:1505.03210v1.

\bibitem{FurediKostochka2023}
Zolt{\'a}n F{\"u}redi and Alexandr Kostochka, \emph{Tur{\'a}n number for bushes}, Electronic Journal of Combinatorics \textbf{32} (2025), no.~4, P4.55, \href{https://arxiv.org/abs/2307.04932v2}{arXiv:2307.04932v2}.

\bibitem{LiuV1}
Mingchang Liu, \emph{{Frankl}-complete sunflowers and extremal families of four-sets}, 2026, Preprint, version V1, Zenodo, 11 September 2026, \href{https://doi.org/10.5281/zenodo.22702735}{doi:10.5281/zenodo.22702735}.

\bibitem{MaricVuckovicZivkovic2019}
Filip Mari\'{c}, Bojan Vu\v{c}kovi\'{c}, and Miodrag \v{Z}ivkovi\'{c}, \emph{Fully automatic, verified classification of all {Frankl}-complete ({FC}(6)) set families}, 2019, \href{https://arxiv.org/abs/1902.08765v1}{arXiv:1902.08765v1}.

\bibitem{MaricZivkovicVuckovic2012}
Filip Mari\'{c}, Miodrag \v{Z}ivkovi\'{c}, and Bojan Vu\v{c}kovi\'{c}, \emph{Formalizing {Frankl}'s conjecture: {FC}-families}, Intelligent Computer Mathematics (Berlin, Heidelberg), Lecture Notes in Computer Science, vol. 7362, Springer, 2012, pp.~248--263.

\bibitem{Morris2006}
Robert Morris, \emph{{FC}-families and improved bounds for {Frankl}'s conjecture}, European Journal of Combinatorics \textbf{27} (2006), no.~2, 269--282, \href{https://arxiv.org/abs/math/0702348v1}{arXiv:math/0702348v1}.

\bibitem{ONeillVerstraete2021}
Jason O'Neill and Jacques Verstra\"{e}te, \emph{Non-trivial $d$-wise intersecting families}, Journal of Combinatorial Theory, Series A \textbf{178} (2021), 105369, \href{https://arxiv.org/abs/1911.01031v1}{arXiv:1911.01031v1}, Section 3.1, Lemma 9.

\bibitem{Poonen1992}
Bjorn Poonen, \emph{Union-closed families}, Journal of Combinatorial Theory, Series A \textbf{59} (1992), no.~2, 253--268.

\bibitem{PulajCutting2020}
Jonad Pulaj, \emph{Cutting planes for families implying {Frankl}'s conjecture}, Mathematics of Computation \textbf{89} (2020), no.~322, 829--857, \href{https://arxiv.org/abs/1702.05947v2}{arXiv:1702.05947v2}.

\bibitem{Pulaj2023}
Jonad Pulaj, \emph{Characterizing 3-sets in union-closed families}, Experimental Mathematics \textbf{32} (2023), no.~2, 350--361, \href{https://arxiv.org/abs/1903.02317v1}{arXiv:1903.02317v1}.

\bibitem{PulajWood2025}
Jonad Pulaj and Kenan Wood, \emph{Local configurations in union-closed families}, Experimental Mathematics \textbf{34} (2025), no.~4, 719--727, \href{https://arxiv.org/abs/2301.01331v2}{arXiv:2301.01331v2}.

\bibitem{Vaughan2004}
Theresa~P. Vaughan, \emph{Three-sets in a union-closed family}, Journal of Combinatorial Mathematics and Combinatorial Computing \textbf{49} (2004), 73--84.

\end{thebibliography}
\end{document}